\documentclass[11pt]{amsart}
\pdfoutput=1

\usepackage[usenames,dvipsnames]{xcolor}   %

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}

\usepackage[letterpaper,margin=1in]{geometry}

\usepackage{lmodern}
\usepackage{microtype}
\usepackage{etoolbox}                 %
\usepackage{lettrine}

\usepackage{mathtools}
\usepackage{amsmath,amssymb,amsfonts,amsxtra,bm}
\usepackage{amsthm}
\usepackage{mathrsfs}
\usepackage{latexsym}
\usepackage{nicefrac}       %

\usepackage{booktabs}
\usepackage{makecell,multirow}       %
\usepackage{colortbl}
\usepackage{graphicx}
\usepackage{epstopdf}
\usepackage{float}
\floatstyle{plaintop}
\restylefloat{table}
\usepackage{footnote, tablefootnote}

\usepackage{enumitem}
\usepackage{algorithm}
\usepackage{algorithmic}
\usepackage{comment}
\usepackage{xspace}
\usepackage{url}
\usepackage[most]{tcolorbox}

\usepackage[round]{natbib}

\usepackage{hyperref}

\numberwithin{equation}{section}

\makeatletter

\definecolor{darkblue}{rgb}{0.0,0.0,0.65}
\definecolor{darkred}{rgb}{0.68,0.05,0.0}
\definecolor{darkgreen}{rgb}{0.0,0.29,0.29}
\definecolor{darkpurple}{rgb}{0.47,0.09,0.29}

\patchcmd{\section}{\scshape}{\fontfamily{ppl}\bfseries\scshape\selectfont}{}{%
  \PackageWarning{aiproofs}{Could not bold the section font; amsart may have changed}}

\newcommand{\aiauthor}{%
  \author[Suvrit Sra]{Suvrit Sra\textsuperscript{\normalfont*}}%
  \thanks{*\,TU Munich, Dept.~of Mathematics, School of CIT; Garching, Germany.
    Email: \texttt{s.sra@tum.de}.}}

\newcommand{\preprintslink}[2]{%
  \thanks{First public release: #2, as v1 in the author's preprint repository,
    \url{https://github.com/suvrit/preprints/tree/main/preprints/#1}; every
    version is kept there with its timestamp.}}
\newcommand{\arxivlink}[1]{%
  \thanks{Also on arXiv: \url{https://arxiv.org/abs/#1}.}}
\newcommand{\preprintsfooter}[2]{%
  \def\ps@firstpage{\ps@plain
    \def\@oddfoot{\hfil\parbox[t]{\textwidth}{\centering\normalfont\scriptsize
      First public release: #2, as v1 in the author's preprint repository,
      \url{https://github.com/suvrit/preprints/tree/main/preprints/#1};
      every version is kept there with its timestamp.\\[3pt]\thepage}\hfil
      \global\topskip\normaltopskip}%
    \let\@evenfoot\@oddfoot
    \def\@oddhead{\@serieslogo\hss}%
    \let\@evenhead\@oddhead}}

\makeatother

\hypersetup{colorlinks=true,linkcolor=red!60!black,citecolor=green!48!black,urlcolor=blue!60!black}
\setlist{nosep,leftmargin=*}

\newcommand{\contriblabel}[1]{{\color{darkblue}\bfseries(#1)}}
\newlist{contributions}{enumerate}{1}
\setlist[contributions]{label=\contriblabel{\arabic*},ref=(\arabic*),
  leftmargin=2.4em,labelsep=0.5em,itemsep=1pt,topsep=2pt}

\newenvironment{aiusage}{\section*{AI usage}}{}

\newcommand{\aiacknowledgements}[1][]{%
  \section*{Acknowledgements}
  \if\relax\detokenize{#1}\relax\else #1\ \fi
  The author (SS) thanks the Alexander von Humboldt (AvH) Foundation for
  their generous support via a Humboldt Professorship in AI.%
}

\newcommand{\reals}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}

\newcommand{\C}{\mathbb{C}}

\newcommand{\Xc}{\mathcal{X}}

\newcommand{\nlsum}{\sum\nolimits}

\DeclareMathOperator{\trace}{tr}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\real}{Re}
\DeclareMathOperator{\imag}{Im}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{example}[theorem]{Example}

\theoremstyle{definition}

\definecolor{cdarkred}{RGB}{180,70,30} %
\definecolor{cdarkgreen}{RGB}{0,130,0} %
\definecolor{azure}{RGB}{240,255,255}
\definecolor{cmidgreen}{RGB}{201,219,216}
\definecolor{clightgreen}{RGB}{200,255,200}
\definecolor{clightgray}{RGB}{240,240,240}
\definecolor{cmygreen}{RGB}{10,120,0}
\definecolor{cmyblue}{RGB}{50,50,255}
\definecolor{sblue}{RGB}{100,100,255}
\definecolor{cmypurple}{RGB}{150,50,180}
\definecolor{cmyred}{RGB}{238, 64,  0}
\definecolor{cdarkblue}{RGB}{30,75,170}
\definecolor{csharpred}{RGB}{255,0,0}

\tcbset{dashedrounded/.style={no borderline,borderline={0.5pt}{0pt}{dashed},arc=4pt}}
\tcbset{supporting/.style={colback=gray!8!white}}
\newtcolorbox{dashedbox}[1][]{
  before={\par\medskip\noindent},
  after={\par\medskip},
  colback=yellow!6!white,
  boxrule=0pt,
  enhanced jigsaw,
  top=2pt,
  left=2pt,
  right=2pt,
  bottom=0pt,
  dashedrounded,
  #1
}

\newtcbox{\tcbmathbox}[1][]{
  nobeforeafter,
  colback=yellow!30!white,
  boxrule=0pt,
  enhanced jigsaw,
  top=0pt,
  left=1pt,
  right=1pt,
  bottom=0pt,
  borderline horizontal={0.5pt}{0pt}{dashed},
  borderline vertical={0.5pt}{0pt}{dashed},
  #1
}

\hypersetup{pdftitle={Sharp roundness inequalities for Schatten classes},pdfauthor={Suvrit Sra}}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\vN}{\mathcal{M}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\PP}{\mathcal{P}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\tp}{\mathsf{T}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\eps}{\varepsilon}
\newcommand{\col}[2]{\begin{bmatrix}#1\\#2\end{bmatrix}}
\newcommand{\scol}[2]{\bigl[\begin{smallmatrix}#1\\#2\end{smallmatrix}\bigr]}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Herm}{Herm}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\CAT}{CAT}


\begin{document}
\title{Sharp roundness inequalities for Schatten classes}
\aiauthor
\date{December 20, 2026}

\begin{abstract}
We prove the inequality $\E\|X-X'\|_1^2+\E\|Y-Y'\|_1^2\le4\,\E\|X-Y\|_1^2$ for independent random variables $X$ and $Y$ in the trace class $S_1$ and independent copies $X'$ and $Y'$ of them; it was conjectured by Hein\"avaara. Consequently the trace class has roundness constant $2\sqrt2$, the best constant in the same inequality without the squares, which answers a question of Naor and Oleszkiewicz. More generally, we determine the roundness constant of every Schatten class $S_p$ for every power $0<s\le2$ in place of the squares. Our main tool is a monotonicity theorem for the roundness constants of arbitrary metric spaces, which may be of independent interest.
\end{abstract}

\preprintslink{schatten}{21 December 2026}
\maketitle
\addtocontents{toc}{\protect\setcounter{tocdepth}{-1}}

\section{Introduction}\label{sec:intro}
Let $X$ and $Y$ be independent random variables with values in a metric space $(\Xc,d)$, and let $X'$ and $Y'$ be independent copies of $X$ and $Y$. How large can the distances $d(X,X')$ and $d(Y,Y')$ within the two laws be, compared with the distance $d(X,Y)$ between them? For each $s>0$, \citet{naoroleszkiewicz2020} introduced the least constant $r_s(\Xc)$ such that
\begin{equation}\label{eq:round}
 \E d(X,X')^s+\E d(Y,Y')^s\le r_s(\Xc)\,\E d(X,Y)^s
\end{equation}
for all such $X$ and $Y$ with finite support. We call $r_s(\Xc)$ the \emph{roundness constant} of $\Xc$ at the moment $s$; a space with $r_s(\Xc)=2$ has generalized roundness $s$ in the sense of Enflo \citep{enflo1970uniform,enflo1970smirnov}, who proved that $r_p(L_p)=2$ for $1\le p\le2$ and used this fact to show that $L_p$ and $L_q$ are not uniformly homeomorphic for distinct $p$ and $q$ in $[1,2]$. Roundness constants thus tell metric spaces apart, and they bound from below the distortion of every bi-Lipschitz embedding of one space into another (Section~\ref{sec:metric}). If $\Xc$ has at least two points, then $2\le r_s(\Xc)\le2^{1+\max\{1,s\}}$, where the lower bound comes from taking $Y$ with the law of $X$, and the upper bound from the triangle inequality. A Hilbert space has $r_2=2$, because the two sides of~\eqref{eq:round} then differ by $2\|\E X-\E Y\|^2$.

\citet[Question~1.4]{naoroleszkiewicz2020} asked for sharp roundness inequalities in the Schatten classes $S_p$, and in particular for the value of $r_1(S_1)$, where $S_1$ is the trace class with the norm $\|A\|_1=\trace|A|$. They showed that $r_1(S_1)\ge2\sqrt2$, using a construction of \citet{brietregevsaket2017} with Clifford matrices, so that $r_1(S_1)>r_1(L_1)=2$. From above they had only the trivial bound $r_1(S_1)\le4$, and they asked, as a more modest question, whether $r_1(S_1)<4$. \citet[Section~2.4]{heinavaara2024} proved that indeed $r_1(S_1)<4$, asked whether $r_1(S_1)=2\sqrt2$, and showed that this value would follow from the quadratic inequality
\begin{equation}\label{eq:quad}
 \E\|X-X'\|_1^2+\E\|Y-Y'\|_1^2\le4\,\E\|X-Y\|_1^2,
\end{equation}
which he conjectured for all independent $S_1$-valued $X$ and $Y$ with finite support, and verified for the matrices of the Clifford construction. (His normalization of the constants differs from ours by a factor of two.) For $L_1$ in place of $S_1$, inequality~\eqref{eq:quad} is a case of \citep[Theorem~1.2]{naoroleszkiewicz2020}, whose proof uses properties of $L_p$ that $S_p$ lacks.

We prove the conjectured inequality~\eqref{eq:quad}, and hence $r_1(S_1)=2\sqrt2$. More generally, we determine the roundness constants of all Schatten classes at all moments $0<s\le2$:
\begin{equation}\label{eq:main-intro}
 r_s(S_p)=
 \begin{cases}
  2^{1+s(1/p-1/2)},&1\le p\le2,\\
  2^{1+s(1-2/p)},&2\le p\le\infty .
 \end{cases}
\end{equation}
For $p\ge2$ and $p/(p-1)\le s\le2$ this value is due to Naor and Oleszkiewicz, who also proved the lower bound at $p=1$; we prove the upper bound in all the other cases.

\subsection{Main contributions}
Throughout, $S_p$ is the Schatten class on $\ell_2$ with the norm $\|A\|_p=(\trace|A|^p)^{1/p}$ for $1\le p<\infty$, and $S_\infty$ is the space of compact operators with the operator norm.

\vskip4pt
\noindent\textbf{\emph{Our main results}} are the following. The first is a fact about arbitrary metric spaces, on which the others rest.
\begin{enumerate}[leftmargin=2.8em,labelsep=0.5em]
\item[\contriblabel{1}] \emph{Maximizing laws are Euclidean.} On a finite metric space we show that two laws that attain $r_s>2$ have disjoint supports, and that these supports can be placed in one Euclidean space so that $d^{s/2}$ is preserved within each law and multiplied by $\sqrt{r_s/2}$ between the laws (Theorem~\ref{thm:lift}). Consequently $(r_s(\Xc)/2)^{1/s}$ is nondecreasing in $s$ for every metric space $\Xc$ (Theorem~\ref{thm:moments}), so inequality~\eqref{eq:quad} gives the sharp constant at every moment $s<2$.
\item[\contriblabel{2}] \emph{The trace class.} We prove~\eqref{eq:quad} in $L_1(\vN,\tau)$ for every von Neumann algebra $\vN$ with a faithful normal tracial state $\tau$ (Theorem~\ref{thm:trace}). The inequality confirms Hein\"avaara's conjecture, and with~\contriblabel{1} it gives $r_s(S_1)=2^{1+s/2}$ for all $0<s\le2$. Its proof rests on an inequality for trace norms of columns of operators (Theorem~\ref{thm:column}), weighted by the Euclidean distances of~\contriblabel{1}.
\item[\contriblabel{3}] \emph{Schatten classes.} We prove~\eqref{eq:main-intro} (Theorem~\ref{thm:main}). For $1<p<2$ the bound $r_2(S_p)\le2^{2/p}$ improves the bound $2^{4/p-1}$ that complex interpolation gives \citep[Theorem~1.5]{naoroleszkiewicz2020}, and it shows that $r_2(S_p)=r_2(L_p)$. For $p\ge2$ the formula holds for $L_p$ as well, which settles a case of \citep[Conjecture~1.3]{naoroleszkiewicz2020} (Remark~\ref{rem:commutative}).
\item[\contriblabel{4}] \emph{Metric geometry.} We show that the complete bipartite graph $K_{n,n}$ embeds in the trace class with distortion $\sqrt{2-2/n}$ and no less, whereas its least distortion in $L_1$ is $2-2/n$ (Proposition~\ref{prop:bipartite}). We also show that $r_s\le2^{1+s/2}$ for $0<s\le2$ in every $\CAT(0)$ space and in the quadratic Wasserstein space over a Hilbert space, and that both bounds are sharp (Proposition~\ref{prop:curvature}).
\end{enumerate}

\vskip8pt
\noindent Finally, we also bound the roundness constants of the noncommutative $L_p$ spaces of an arbitrary von Neumann algebra (Appendix~\ref{app:lp}), and we prove a version of~\eqref{eq:quad} with an explicit remainder for random Hermitian matrices of a common trace, such as density matrices, whose differences have rank at most four (Appendix~\ref{app:remainder}).

\section{Euclidean realization and monotonicity in the moment}\label{sec:extremal}
In this section $(\Xc,d)$ is a metric space with at least two points, and we study the pairs of laws that attain its roundness constant. We show that such a pair has a Euclidean realization (Theorem~\ref{thm:lift}). We use the realization here to compare the roundness constants at different moments (Theorem~\ref{thm:moments}), and in Sections~\ref{sec:trace} and~\ref{sec:schatten} to weight the atoms of the two laws.

For independent $X$ and $Y$ with finite support, with laws $\pi$ and $\nu$ and independent copies $X'$ and $Y'$, we write the three moments as
\[
 a_s=\E d(X,X')^s,\qquad b_s=\E d(Y,Y')^s,\qquad c_s=\E d(X,Y)^s .
\]
Thus $r_s(\Xc)$ is the supremum of $(a_s+b_s)/c_s$ over the pairs of laws with $c_s>0$, the only excluded pairs being those in which both laws are the same point mass, and we call a pair that attains the supremum a \emph{maximizing pair}. Although we defined $r_s(\Xc)$ through laws with finite support, inequality~\eqref{eq:round} then holds for all independent Borel random variables $X$ and $Y$ with separable range and finite $s$th moment. Indeed, mapping each point to the nearest of the first $n$ points of a dense sequence that begins with a base point gives approximations with finite support, and the three moments converge by dominated convergence.

Why should a maximizing pair be Euclidean? For fixed supports, $a_s+b_s-r_s(\Xc)c_s$ is a quadratic form in the two laws, which is nowhere positive and vanishes at a maximizing pair. The second-order condition at this maximum says that the matrix of the form is conditionally negative semidefinite, and by Schoenberg's theorem such a matrix consists of the squared distances of points of a Euclidean space. Its entries between the two laws carry the factor $\tfrac12r_s(\Xc)$, so these points preserve $d^{s/2}$ within each law and stretch it between the laws.

\begin{theorem}[Euclidean realization]\label{thm:lift}
Let $(\Xc,d)$ be a metric space and let $s>0$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item Let $\{x_i\}$ and $\{y_j\}$ be disjoint finite subsets of $\Xc$. Suppose that vectors $u_i$ and $v_j$ of a Euclidean space and a number $\lambda>0$ satisfy, for all indices,
\begin{equation}\label{eq:lift}
 \|u_i-u_k\|^2=d(x_i,x_k)^s,\qquad \|v_j-v_l\|^2=d(y_j,y_l)^s,\qquad \|u_i-v_j\|^2=\lambda^2d(x_i,y_j)^s,
\end{equation}
and that the convex hulls of $\{u_i\}$ and $\{v_j\}$ intersect. Then $r_s(\Xc)\ge2\lambda^2$.
\item Suppose that $\Xc$ is finite and that $R=r_s(\Xc)>2$. Then some pair of laws attains $R$. Every such pair $(\pi,\nu)$ has disjoint supports $\{x_i\}$ and $\{y_j\}$, and there are vectors $u_i$ and $v_j$ that satisfy~\eqref{eq:lift} with $\lambda^2=R/2$ and $\nlsum_i\pi_iu_i=\nlsum_j\nu_jv_j$.
\end{enumerate}
In particular, $r_s(\Xc)/2$ is the supremum of $1$ and of the numbers $\lambda^2$ that occur in~\textup{(a)}.
\end{theorem}
\begin{proof}
\emph{\textbf{The variance identity.}} Let $u_i$, $v_j$ and $\lambda$ satisfy~\eqref{eq:lift}, and let $\pi$ and $\nu$ be probability vectors on $\{x_i\}$ and $\{y_j\}$. For independent random vectors $U$ and $V$ with $\Pr(U=u_i)=\pi_i$ and $\Pr(V=v_j)=\nu_j$, and independent copies $U'$ and $V'$, we have $2\E\|U-V\|^2-\E\|U-U'\|^2-\E\|V-V'\|^2=2\|\E U-\E V\|^2$, that is,
\begin{equation}\label{eq:remainder}
 2\lambda^2c_s-a_s-b_s=2\bigl\|\nlsum_i\pi_iu_i-\nlsum_j\nu_jv_j\bigr\|^2 .
\end{equation}
If the convex hulls intersect, we let $\pi$ and $\nu$ represent a common point. The right side of the identity~\eqref{eq:remainder} then vanishes, and $c_s>0$ because the two sets are disjoint, so $r_s(\Xc)\ge2\lambda^2$, proving~(a).

\emph{\textbf{Maximizing pairs are disjoint.}} Let $\Xc$ be finite with $R>2$. We regard laws as column vectors indexed by $\Xc$ and put $D=(d(z,z')^s)_{z,z'\in\Xc}$, so that
\[
 \frac{a_s+b_s}{c_s}-2=\frac{(\pi-\nu)^\tp D(\pi-\nu)}{\pi^\tp D\nu}.
\]
Since $R>2$, we need only consider pairs for which the numerator is positive. Let $\sigma$ be the coordinatewise minimum of $\pi$ and $\nu$, so that $\pi_0=\pi-\sigma$ and $\nu_0=\nu-\sigma$ are nonzero and have disjoint supports. Replacing $(\pi,\nu)$ by $(\pi_0,\nu_0)$ does not change the numerator, and it lowers the denominator by $\sigma^\tp D(\pi_0+\nu_0)+\sigma^\tp D\sigma$, which is positive when $\sigma\ne0$, because $\pi_0+\nu_0$ charges at least two points and the entries of $D$ off the diagonal are positive. Rescaling $\pi_0$ and $\nu_0$ by their common mass does not change the quotient. Hence a pair whose supports meet is not maximizing, and $R$ is the supremum over the pairs with disjoint supports. These pairs form a finite union of products of simplices, on which the denominator is at least the least positive entry of $D$, so the supremum is attained.

\emph{\textbf{Second-order conditions.}} Let $(\pi,\nu)$ attain $R$. We discard the points of weight zero and write $A$, $B$ and $C$ for the blocks of $D$ that correspond to pairs of points in the support of $\pi$, in the support of $\nu$, and in both, respectively. Let
\[
 D_R=\begin{pmatrix}A&\tfrac R2C\\[2pt] \tfrac R2C^\tp&B\end{pmatrix},
 \qquad h=\begin{pmatrix}\pi\\-\nu\end{pmatrix},
\]
so that $h^\tp D_Rh=a_s+b_s-Rc_s=0$. Let $z=(z_1,z_2)$ be a vector whose two blocks each sum to zero. For small $|t|$ the vectors $\pi+tz_1$ and $\nu-tz_2$ are laws, and $(h+tz)^\tp D_R(h+tz)$ is the value of $a_s+b_s-Rc_s$ for them, which is at most zero. This quadratic polynomial in $t$ vanishes at $t=0$, hence $z^\tp D_Rh=0$ and $z^\tp D_Rz\le0$. Every vector $w$ with total sum zero has the form $z+\alpha h$, where $\alpha$ is the sum of its first block, and therefore $w^\tp D_Rw=z^\tp D_Rz\le0$. Thus the symmetric matrix $D_R$, whose diagonal is zero, is conditionally negative semidefinite, and by Schoenberg's theorem it is the matrix of squared distances of points $u_i$ and $v_j$ of a Euclidean space. These points satisfy~\eqref{eq:lift} with $\lambda^2=R/2$, and the identity~\eqref{eq:remainder} shows that $\nlsum_i\pi_iu_i=\nlsum_j\nu_jv_j$, which completes~(b). The last assertion follows from~(a) and~(b), because $r_s(\Xc)$ is the supremum of the roundness constants of the finite subsets of $\Xc$.
\end{proof}

\begin{example}\label{ex:four}
\upshape Let $X$ be uniform on $\{\pm\tfrac12I_2\}$ and $Y$ uniform on $\{\pm\tfrac12\diag(1,-1)\}$, as diagonal matrices in $S_p$. The distance between the two atoms of each law is $2^{1/p}$ and every distance between the laws is $1$, so that
\[
 a_s=b_s=\tfrac12\,2^{s/p},\qquad c_s=1,\qquad (a_s+b_s)/c_s=2^{s/p}.
\]
For $p=1$ and $s=2$ the points $\pm e_1$ and $\pm e_2$ of the plane satisfy~\eqref{eq:lift} with $\lambda^2=2$, and the two segments cross at the origin. We shall see that this pair of laws attains $r_2(S_p)$ for every $1\le p\le2$.
\end{example}

By Theorem~\ref{thm:lift}, a maximizing pair is a signed measure $h=(\pi,-\nu)$ on points of a Euclidean space, of total mass zero and with barycenter zero. For such measures the kernel $\|w-w'\|^{2t}$ is positive semidefinite when $1<t<2$, and this positivity lets us pass from the moment $s$ to $st$.

\begin{theorem}[Monotonicity in the moment]\label{thm:moments}
For every metric space $\Xc$ with at least two points, the function $s\mapsto(r_s(\Xc)/2)^{1/s}$ is nondecreasing on $(0,\infty)$. If $\Xc$ is finite and $r_s(\Xc)>2$, then its value at every $u>s$ is strictly larger than its value at $s$.
\end{theorem}
\begin{proof}
\emph{\textbf{A positivity property.}} Let $1<t<2$, let $w_1,\ldots,w_m$ be points of a Euclidean space, and let $h_1,\ldots,h_m$ be real numbers with $\nlsum_ih_i=0$ and $\nlsum_ih_iw_i=0$. We claim that
\begin{equation}\label{eq:positive}
 \nlsum_{i,k}h_ih_k\|w_i-w_k\|^{2t}\ge0,
\end{equation}
with strict inequality for distinct points and $h\ne0$. For $v\ge0$, integrating by parts twice gives
\[
 v^t=\frac{t(t-1)}{\Gamma(2-t)}\int_0^\infty\bigl(e^{-\theta v}-1+\theta v\bigr)\theta^{-1-t}\dd\theta .
\]
We apply this formula with $v=\|w_i-w_k\|^2$ and sum against $h_ih_k$. The constant terms cancel because $\nlsum_ih_i=0$, and the linear terms cancel because $\nlsum_{i,k}h_ih_k\|w_i-w_k\|^2=-2\|\nlsum_ih_iw_i\|^2=0$. The remaining terms are nonnegative for every $\theta$, because a standard Gaussian vector $g$ on the span of the points satisfies
\[
 \nlsum_{i,k}h_ih_ke^{-\theta\|w_i-w_k\|^2}=\E\bigl|\nlsum_ih_ie^{\ii\sqrt{2\theta}\langle g,w_i\rangle}\bigr|^2 .
\]
Hence~\eqref{eq:positive} holds. If the points are distinct and $h\ne0$, the left side of the last display tends to $\nlsum_ih_i^2>0$ as $\theta\to\infty$, so the inequality is strict.

\emph{\textbf{Finite spaces.}} Let $\Xc$ be finite with $R=r_s(\Xc)>2$, and let $1<t<2$. We take a pair $(\pi,\nu)$ that attains $R$, with the points $u_i$ and $v_j$ of Theorem~\ref{thm:lift}(b), and we apply the inequality~\eqref{eq:positive} to these points with the coefficients $\pi_i$ and $-\nu_j$. Both hypotheses hold, and the points are distinct. Since their squared distances are $d^s$ within each law and $\tfrac R2d^s$ between the laws, the strict form of~\eqref{eq:positive} reads
\[
 a_{st}+b_{st}-2(R/2)^tc_{st}>0,\qquad\text{so that}\qquad (r_{st}(\Xc)/2)^{1/(st)}>(R/2)^{1/s}.
\]
In particular $r_{st}(\Xc)>2$, and the argument can be repeated at the moment $st$. Given $u>s$, we choose $m$ so that $t=(u/s)^{1/m}<2$ and repeat the argument $m$ times, which proves the strict inequality. If $r_s(\Xc)=2$, the weak inequality holds because $r_u(\Xc)\ge2$.

\emph{\textbf{General spaces.}} The constant $r_s(\Xc)$ is the supremum of the constants of the finite subsets of $\Xc$, and for each finite subset the function is nondecreasing.
\end{proof}

We shall use Theorem~\ref{thm:moments} in the following form, which reduces every moment $s<2$ to $s=2$.

\begin{corollary}\label{cor:extrap}
If $r_2(\Xc)\le K$, then $r_s(\Xc)\le2(K/2)^{s/2}$ for $0<s\le2$. If moreover $K>2$ and $s<2$, then no pair of laws with finite support and $c_s>0$ satisfies $a_s+b_s=2(K/2)^{s/2}c_s$.
\end{corollary}
\begin{proof}
The bound is Theorem~\ref{thm:moments}. Suppose that a pair of laws with finite support attains equality for some $s<2$, and let $F$ be the union of their supports. Then $r_s(F)=2(K/2)^{s/2}>2$, and the strict part of Theorem~\ref{thm:moments} gives $r_2(F)>K$, which contradicts $r_2(F)\le r_2(\Xc)$.
\end{proof}

\section{The trace class}\label{sec:trace}
Our first main result is the quadratic inequality~\eqref{eq:quad}, together with the roundness constants of the trace class that follow from it. We prove the inequality in $L_1(\vN,\tau)$ for a von Neumann algebra $\vN$ with a faithful normal tracial state $\tau$, where $\|A\|_q^q=\tau(|A|^q)$ for $q>0$. The reader may take $\vN=M_n(\C)$ with the normalized trace throughout, which is all that the Schatten classes need.

\begin{dashedbox}
\begin{theorem}[Trace class]\label{thm:trace}
Let $\vN$ be a von Neumann algebra with a faithful normal tracial state $\tau$. Then $r_2(L_1(\vN,\tau))\le4$. In particular, if $X$ and $Y$ are independent $S_1$-valued random variables with finite second moments, and $X'$ and $Y'$ are independent copies of them, then
\begin{equation}\label{eq:quad-thm}
 \E\|X-X'\|_1^2+\E\|Y-Y'\|_1^2\le4\,\E\|X-Y\|_1^2 .
\end{equation}
Moreover $r_s(S_1)=2^{1+s/2}$ for every $0<s\le2$, and in particular $r_1(S_1)=2\sqrt2$. The laws of Example~\ref{ex:four} attain equality in~\eqref{eq:quad-thm}; for $s<2$ no laws with finite support attain $r_s(S_1)$.
\end{theorem}
\end{dashedbox}

By Theorem~\ref{thm:lift} it suffices to prove~\eqref{eq:quad-thm} for a pair of laws that maximizes $(a_2+b_2)/c_2$ on a finite set of operators, and for such a pair the distances in trace norm within each law are distances of points of a Euclidean space. We use this fact as follows. By trace duality, a bound for $a_2+b_2$ in terms of $c_2$ amounts to operators $K_{ij}$ with $\E\|K_{ij}\|_{\op}^2\le1$ whose pairing with the differences $X_i-Y_j$ of the atoms is $\tfrac12\sqrt{a_2+b_2}$. We build each $K_{ij}$ as the product of two columns of operators, one attached to each law, and we obtain the columns by the Hahn--Banach theorem from an inequality for trace norms of columns, in which the Euclidean distances of the law appear as weights.

\subsection{An inequality for columns of operators}
We begin with the inequality in which the Euclidean distances enter. It concerns columns of two operators, with a top that depends on the atom and a bottom that all the atoms share. For $Z,W\in\vN$ and $q>0$, the column with top $Z$ and bottom $W$ has the norm
\[
 \Bigl\|\col ZW\Bigr\|_q^q=\tau\bigl((Z^*Z+W^*W)^{q/2}\bigr).
\]
Let $x_1,\ldots,x_m$ be points of a Euclidean space with probability weights $\pi_i>0$, and let the indices $i$ and $k$ be independent with the law $\pi$, so that $\E$ averages over both and $\E_i$ over one. After a translation and a scaling we may assume that $\E x_i=0$ and $\E\|x_i-x_k\|^2=1$, and we set
\begin{equation}\label{eq:weights}
 d_{ik}=\|x_i-x_k\|,\qquad f_i^2=\E_kd_{ik}^2=\|x_i\|^2+\tfrac12 .
\end{equation}
Here $\E\|x_i\|^2=\tfrac12$, so that $\E f_i^2=1$ and $f_i\ge2^{-1/2}$.

\begin{theorem}[Column inequality]\label{thm:column}
Let $d_{ik}$ and $f_i$ be as in~\eqref{eq:weights}, and let $W,Z_1,\ldots,Z_m\in\vN$ be such that every difference $Z_i-Z_k$ is self-adjoint. Then, for $0<q<2$,
\begin{equation}\label{eq:column-q}
 \E d_{ik}^{2-q}\|Z_i-Z_k\|_q^q+2^{q/2}\|W\|_q^q\le2\,\E f_i^{2-q}\Bigl\|\col{Z_i}{W}\Bigr\|_q^q .
\end{equation}
In particular,
\begin{equation}\label{eq:column}
 \E d_{ik}\|Z_i-Z_k\|_1+\sqrt2\,\|W\|_1\le2\,\E f_i\Bigl\|\col{Z_i}{W}\Bigr\|_1 .
\end{equation}
\end{theorem}

The hypothesis allows the tops $Z_i$ a common part that is not self-adjoint, a freedom that Lemma~\ref{lem:dual} turns into the relation $\E V_i=0$. When $W=0$, inequality~\eqref{eq:column} follows from the triangle inequality and $\E_kd_{ik}\le f_i$, and when every $Z_i=0$ it follows from $f_i\ge2^{-1/2}$; the theorem states that both terms fit on the left side together.

The power $v^{q/2}$ is an average of the functions $\log(1+v/t)$ over $t>0$, so it suffices to prove the analogue of~\eqref{eq:column-q} with these logarithms in place of the powers, which is inequality~\eqref{eq:log} below. Logarithms have the advantage that the determinant is multiplicative. For $j\ge1$ let $\tau_j=\tau\otimes\trace_j$ on $M_j(\vN)$, where $\trace_j$ is the ordinary trace, so that $\tau_j(1)=j$, and for an invertible $C\in M_j(\vN)$ let $\ell(C)=\tau_j(\log|C|)$. For matrices, $\ell(C)$ is a multiple of $\log|\det C|$, and in general it is the logarithm of the determinant of \citet{fugledekadison1952}; see also \citep{delaharpe2013}. We use three properties of $\ell$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item $\ell(CD)=\ell(C)+\ell(D)$ for invertible $C$ and $D$;
\item if $C$ is block triangular with invertible diagonal blocks, then $\ell(C)$ is the sum of the values of $\ell$ on these blocks;
\item the function $A\mapsto\tau_j(\log A)$ is concave on the positive invertible elements.
\end{enumerate}
Property~(iii) holds because the logarithm is operator concave, and Lemma~\ref{lem:det} in Appendix~\ref{app:lp} proves~(i) and~(ii).

\begin{proof}[\textbf{Proof of Theorem~\ref{thm:column}}]
\emph{\textbf{Two graph subspaces.}} The proof studies an operator $\Theta_{ik}$ that measures the angle between the graphs of two operators built from $Z_i$, $Z_k$ and $W$, with the points $x_i$ entering through Clifford matrices. Its logarithmic determinant factorizes into the terms of~\eqref{eq:log}, and its trace is bounded on average. Let $e_0$ be a unit vector orthogonal to every $x_i$, and let $J$ be a real-linear map from the span of $e_0$ and the points $x_i$ into the Hermitian $N\times N$ matrices such that $J(x)^2=\|x\|^2I_N$ for every $x$; for instance, on the complexified exterior algebra one may take exterior multiplication by $x$ plus its adjoint. By polarization, $J(x)J(y)+J(y)J(x)=2\langle x,y\rangle I_N$, so $J_0=J(e_0)$ is a Hermitian unitary that anticommutes with every $J(x_i)$. We fix $t>0$, write $B=W^*W$, and define in $M_N(\vN)=\vN\otimes M_N(\C)$ the elements
\begin{gather*}
 H=(B+\tfrac t2)^{1/2}\otimes I_N,\qquad A_i=Z_i\otimes J_0+\sqrt t\,1\otimes J(x_i),\qquad D_i=H^2+A_i^*A_i,\\
 \Gamma_i=\col{H}{A_i}D_i^{-1/2},\qquad \Theta_{ik}=\Gamma_i^*(1-\Gamma_k\Gamma_k^*)\Gamma_i .
\end{gather*}
Since $D_i\ge\tfrac t2$, each $\Gamma_i$ is an isometry, whose range is the graph of $A_iH^{-1}$, and $0\le\Theta_{ik}\le1$. We compute the logarithmic determinant of $\Theta_{ik}$ when $d_{ik}>0$. Let $\Delta_{ik}=Z_i-Z_k$. Since $\Delta_{ik}$ is self-adjoint and $J_0$ anticommutes with $J(x_i-x_k)$, the element $A_i-A_k$ is self-adjoint and $(A_i-A_k)^2=(\Delta_{ik}^2+td_{ik}^2)\otimes I_N$, so $A_i-A_k$ is invertible. Then $C=[\,\Gamma_k\ \ \Gamma_i\,]\in M_{2N}(\vN)$ satisfies
\[
 C\begin{pmatrix}D_k^{1/2}&0\\0&D_i^{1/2}\end{pmatrix}\begin{pmatrix}1&-1\\0&1\end{pmatrix}
 =\begin{pmatrix}H&0\\ A_k&A_i-A_k\end{pmatrix},
\]
so $C$ is invertible, and with $U=\Gamma_k^*\Gamma_i$ we have
\[
 C^*C=\begin{pmatrix}1&0\\U^*&1\end{pmatrix}\begin{pmatrix}1&0\\0&\Theta_{ik}\end{pmatrix}\begin{pmatrix}1&U\\0&1\end{pmatrix}.
\]
Hence $\Theta_{ik}$ is invertible. Evaluating $\ell(C^*C)=2\ell(C)$ through the two factorizations, by properties~(i) and~(ii), we obtain
\begin{equation}\label{eq:graphdet}
 \tau_N(\log\Theta_{ik})=\tau_N(\log H^2)+\tau_N\bigl(\log(A_i-A_k)^2\bigr)-\tau_N(\log D_i)-\tau_N(\log D_k).
\end{equation}

\emph{\textbf{A trace bound.}} Let $\Pi=\E_if_i^2\Gamma_i\Gamma_i^*$, an element of $M_{2N}(\vN)$ with $\tau_{2N}(\Pi)=N\,\E f_i^2=N$. By the trace property,
\begin{equation}\label{eq:trace}
 \E f_i^2f_k^2\,\tau_N(\Theta_{ik})=\tau_{2N}(\Pi)-\tau_{2N}(\Pi^2)\le\tfrac N2,
\end{equation}
because $\Pi-\Pi^2\le\tfrac14$ and $\tau_{2N}(1)=2N$. Let $\alpha_{ik}=d_{ik}^2/(2f_i^2f_k^2)$. When $d_{ik}>0$, the inequality $\log x\le x-1$ applied to $\Theta_{ik}/\alpha_{ik}$ gives $d_{ik}^2\tau_N(\log(\Theta_{ik}/\alpha_{ik}))\le2f_i^2f_k^2\tau_N(\Theta_{ik})-Nd_{ik}^2$. We write $\E_+$ for the sum over the pairs with $d_{ik}>0$, with the weights $\pi_i\pi_k$. Since $\E d_{ik}^2=1$ and $\Theta_{ik}\ge0$, the bound~\eqref{eq:trace} yields
\begin{equation}\label{eq:tangent}
 \E_+d_{ik}^2\,\tau_N\bigl(\log(\Theta_{ik}/\alpha_{ik})\bigr)\le2\,\E f_i^2f_k^2\,\tau_N(\Theta_{ik})-N\le0 .
\end{equation}

\emph{\textbf{The logarithmic inequality.}} We now bound $\tau_N(\log D_i)$ from above. Anticommutation gives
\[
 D_i=(Z_i^*Z_i+B+tf_i^2)\otimes I_N+\sqrt t\,(Z_i^*-Z_i)\otimes J_0J(x_i),
\]
and conjugation by $1\otimes J_0$ fixes the first term and changes the sign of the second. By the concavity~(iii), applied to $D_i$ and its conjugate, $\tau_N(\log D_i)\le N\tau(\log(Z_i^*Z_i+B+tf_i^2))$. For $S\ge0$ in $\vN$ let $L(S)=\tau(\log(1+S))$. The terms $\log D_i$ and $\log D_k$ enter the identity~\eqref{eq:graphdet} with a minus sign, and $\tfrac t2\cdot td_{ik}^2/(t^2f_i^2f_k^2)=\alpha_{ik}$, so
\[
 \frac1N\tau_N\bigl(\log(\Theta_{ik}/\alpha_{ik})\bigr)\ge L\Bigl(\frac{\Delta_{ik}^2}{td_{ik}^2}\Bigr)+L\Bigl(\frac{2B}{t}\Bigr)-L_i-L_k,\qquad L_i=L\Bigl(\frac{Z_i^*Z_i+B}{tf_i^2}\Bigr).
\]
We multiply by $d_{ik}^2$, apply $\E_+$, and use the bound~\eqref{eq:tangent} together with $\E_kd_{ik}^2=f_i^2$. The result is
\begin{equation}\label{eq:log}
 \E_+d_{ik}^2L\Bigl(\frac{\Delta_{ik}^2}{td_{ik}^2}\Bigr)+L\Bigl(\frac{2B}{t}\Bigr)\le2\,\E_if_i^2L\Bigl(\frac{Z_i^*Z_i+B}{tf_i^2}\Bigr).
\end{equation}

\emph{\textbf{Integration.}} For $0<\gamma<1$ and $v\ge0$, an integration by parts and the beta integral give
\[
 \frac{\gamma\sin(\pi\gamma)}{\pi}\int_0^\infty t^{\gamma-1}\log(1+v/t)\dd t=v^\gamma .
\]
We integrate~\eqref{eq:log} against $t^{q/2-1}\dd t$ and apply this identity with $\gamma=q/2$ to each of its terms, which are nonnegative, through the spectral theorem. Since $d_{ik}^2(\Delta_{ik}^2/d_{ik}^2)^{q/2}=d_{ik}^{2-q}|\Delta_{ik}|^q$, and similarly for the other two terms, the result is~\eqref{eq:column-q}.
\end{proof}

\subsection{Duality and the proof of the quadratic inequality}
We now dualize the column inequality~\eqref{eq:column}. It bounds a linear functional on columns, and from this bound we obtain, by the Hahn--Banach theorem, columns of operators with controlled norms. In the next lemma the self-adjoint elements $X_i$ are unrelated to the points $x_i$ that define the weights; we connect them when we apply the lemma.

\begin{lemma}\label{lem:dual}
Let $d_{ik}$ and $f_i$ be as in~\eqref{eq:weights}, let $X_1,\ldots,X_m\in\vN$ be self-adjoint, and let $S_{ik}=\sgn(X_i-X_k)$, where $\sgn(0)=0$. Then there are $V_i,T_i\in\vN$ such that
\begin{equation}\label{eq:dualcol}
 V_i^*V_i+T_i^*T_i\le f_i^2,\qquad \E V_i=0,\qquad \E T_i=2^{-1/2},\qquad \tfrac12(V_i+V_i^*)=\E_kd_{ik}S_{ik}.
\end{equation}
Consequently $\E_i\real\tau(V_i^*X_i)=\tfrac12\E d_{ik}\|X_i-X_k\|_1$.
\end{lemma}
\begin{proof}
We give the families $(Z_i,W_i)_i$ of columns over $L_1(\vN,\tau)$ the norm $\E_if_i\|\scol{Z_i}{W_i}\|_1$. Let $\mathcal E$ be the real subspace of the families with entries in $\vN$, a common bottom $W_i=W$, and self-adjoint differences $Z_i-Z_k$, and define on $\mathcal E$ the functional
\[
 \Phi(Z,W)=\tfrac12\E d_{ik}\real\tau\bigl(S_{ik}(Z_i-Z_k)\bigr)+2^{-1/2}\real\tau(W).
\]
Since $\|S_{ik}\|_{\op}\le1$, trace duality and the column inequality~\eqref{eq:column} show that $|\Phi|$ is at most the norm on $\mathcal E$. By the Hahn--Banach theorem, $\Phi$ extends to a real-linear functional of norm at most one on all families. A real-linear functional is the real part of a complex-linear one of the same norm, and a column is a matrix in $L_1(M_2(\vN),\tau_2)$ whose second column vanishes. The duality between $L_1(M_2(\vN),\tau_2)$ and $M_2(\vN)$ represents the extension as $\E_i\real\tau(V_i^*Z_i+T_i^*W_i)$, where the column with top $V_i$ and bottom $T_i$ has operator norm at most $f_i$, the first relation in~\eqref{eq:dualcol}.

The other relations follow by testing the representation on $\mathcal E$. Families with a constant top $Z_i=Z$ and $W=0$, for arbitrary $Z\in\vN$, give $\E V_i=0$, and families with $Z_i=0$ and arbitrary $W$ give $\E T_i=2^{-1/2}$. For self-adjoint tops and $W=0$, the antisymmetry of $S_{ik}$ gives $\Phi=\E_i\tau((\E_kd_{ik}S_{ik})Z_i)$, and varying one top at a time gives the last relation. Finally, the choice $Z_i=X_i$ and $W=0$ gives $\E_i\real\tau(V_i^*X_i)=\tfrac12\E d_{ik}\tau(S_{ik}(X_i-X_k))$, which is the stated consequence.
\end{proof}

We call the columns with top $V_i$ and bottom $T_i$ the \emph{dual columns} of the family $(X_i)$. By the last assertion of the lemma, their tops recover the distances within the family when paired with the $X_i$. Their bottoms have the scalar mean $2^{-1/2}$, and this mean is what lets us multiply the dual columns of two different laws: in the product $K_{ij}$ below, averaging over the atoms of one law leaves the tops of the other. The tops $V_i$ need not be self-adjoint, and we cannot replace them by their self-adjoint parts. For example, $V=e_{12}$ and $T=e_{11}$ in $M_2(\C)$ have $V^*V+T^*T=I_2$, while $\tfrac14(V+V^*)^2+T^*T=\tfrac14I_2+e_{11}$. Accordingly, the estimate of operator norms below uses the columns themselves, and only the pairing with the self-adjoint elements $X_i$ uses the self-adjoint parts.

\begin{proof}[\textbf{Proof of the inequality $r_2(L_1(\vN,\tau))\le4$}]
\emph{\textbf{Reductions.}} The map $A\mapsto\bigl(\begin{smallmatrix}0&A\\A^*&0\end{smallmatrix}\bigr)$ is a real-linear isometry of $L_1(\vN,\tau)$ into the self-adjoint part of $L_1(M_2(\vN),\tfrac12\tau_2)$, and $\vN$ is dense in $L_1(\vN,\tau)$. It therefore suffices to prove that $r_2(F)\le4$ for every finite set $F$ of self-adjoint elements of $\vN$, with the distance of the trace norm. Suppose that $r_2(F)>4$. By Theorem~\ref{thm:lift}(b) some pair of laws on $F$ attains $r_2(F)$; let $X_i$ and $Y_j$ be their atoms, with weights $\pi_i$ and $\nu_j$, and write $a=a_2$, $b=b_2$ and $c=c_2$. Then $a+b>4c$, and we may assume that $a\ge b$. If $b=0$, the second law is a point mass at some $Y_0$, and $a\le\E(\|X-Y_0\|_1+\|X'-Y_0\|_1)^2\le4c$, which is impossible. Hence $b>0$.

\emph{\textbf{Dual columns.}} By Theorem~\ref{thm:lift}(b) with $s=2$, the numbers $\|X_i-X_k\|_1$ are the distances of points of a Euclidean space. After centering and scaling by $a^{-1/2}$, these points and the weights $\pi_i$ satisfy~\eqref{eq:weights} with $d_{ik}=\|X_i-X_k\|_1/\sqrt a$. Lemma~\ref{lem:dual} gives $V_i$ and $T_i$ with the bounds $f_i$ and
\[
 \E_i\real\tau(V_i^*X_i)=\tfrac12\E d_{ik}\|X_i-X_k\|_1=\tfrac12\sqrt a .
\]
In the same way the second law, with the distances $\|Y_j-Y_l\|_1/\sqrt b$, provides $U_j$ and $L_j$ with bounds $g_j$ such that $\E g_j^2=1$ and $\E_j\real\tau(U_j^*Y_j)=\tfrac12\sqrt b$.

\emph{\textbf{The product.}} To weight the two pairings in the ratio $\sqrt a:\sqrt b$, we set
\[
 \beta=\sqrt{\frac{2b}{a+b}}\le1,\qquad \rho=\sqrt{1-\tfrac12\beta^2}=\sqrt{\frac a{a+b}},\qquad (u,v)=\rho^{-1}\bigl(2^{-1/2}\beta,\sqrt{1-\beta^2}\bigr),
\]
so that $u^2+v^2=1$, and we define
\[
 Q_j=u\beta L_j+v\sqrt{1-\beta^2},\qquad K_{ij}=V_i^*Q_j-\beta\,T_i^*U_j .
\]
Then $\E_jQ_j=\rho$. Since $Q_j$ is the image of the column with entries $\beta L_j$ and $\sqrt{1-\beta^2}$ under the row contraction $(u,v)$,
\[
 Q_j^*Q_j+\beta^2U_j^*U_j\le\beta^2(L_j^*L_j+U_j^*U_j)+1-\beta^2\le\beta^2g_j^2+1-\beta^2 .
\]
The operator $K_{ij}$ is the product of the adjoint of the column $(V_i,T_i)$ with the column $(Q_j,-\beta U_j)$. Hence $\|K_{ij}\|_{\op}\le f_i(\beta^2g_j^2+1-\beta^2)^{1/2}$, and by independence
\begin{equation}\label{eq:budget}
 \E\|K_{ij}\|_{\op}^2\le\E f_i^2\,\bigl(\beta^2\E g_j^2+1-\beta^2\bigr)=1 .
\end{equation}
By the relations~\eqref{eq:dualcol} the conditional means are $\E_jK_{ij}=\rho V_i^*$ and $\E_iK_{ij}=-2^{-1/2}\beta U_j$. Since $Y_j$ is self-adjoint, $\real\tau(U_jY_j)=\real\tau(U_j^*Y_j)$, and therefore
\[
 \E\real\tau\bigl(K_{ij}(X_i-Y_j)\bigr)=\rho\,\E_i\real\tau(V_i^*X_i)+2^{-1/2}\beta\,\E_j\real\tau(U_j^*Y_j)=\tfrac12\bigl(\rho\sqrt a+2^{-1/2}\beta\sqrt b\bigr)=\tfrac12\sqrt{a+b}.
\]
On the other hand, trace duality, the Cauchy--Schwarz inequality and the bound~\eqref{eq:budget} show that the left side is at most $(\E\|K_{ij}\|_{\op}^2)^{1/2}\sqrt c\le\sqrt c$. Thus $a+b\le4c$, a contradiction.
\end{proof}

\subsection{Sharpness}
The lower bound $r_s(S_1)\ge2^{1+s/2}$ is due to \citet[Remark~3.1]{naoroleszkiewicz2020}, who obtained it from a map of \citet{brietregevsaket2017} for families of $n$ matrices and $n\to\infty$. We use the regular simplices suggested by \citet[pp.~63--64]{heinavaara2024}, and we place the two families of Clifford matrices in separate tensor factors, which makes all the matrices self-adjoint and covers every $S_p$ at once.

\begin{proposition}\label{prop:simplex}
For each $n\ge2$ there are self-adjoint matrices $X_1,\ldots,X_n$ and $Y_1,\ldots,Y_n$ of a common size such that, in the norm $\|\cdot\|_p$ of the normalized trace and for every $1\le p<\infty$,
\[
 \|X_i-X_k\|_p=\|Y_i-Y_k\|_p=\sqrt{2n/(n-1)}\quad(i\ne k),\qquad \|X_i-Y_j\|_p=2^{1-1/p}\quad\text{for all }i,j .
\]
\end{proposition}
\begin{proof}
Let $v_i=\sqrt{n/(n-1)}\,(e_i-\tfrac1n\nlsum_ke_k)$, the vertices of a regular simplex of unit vectors in $\reals^n$ with $\|v_i-v_k\|^2=2n/(n-1)$, and let $J$ be a map as in the proof of Theorem~\ref{thm:column}, defined on the span of $\reals^n$ and a unit vector $e_0$ orthogonal to it, with values in $M_N(\C)$. We put $X_i=J(v_i)\otimes I_N$ and $Y_j=I_N\otimes J(v_j)$. Every $(X_i-X_k)^2$ with $i\ne k$ is $2n/(n-1)$ times the identity, which gives the first formula. Each $J(v_i)$ is a Hermitian unitary that $J(e_0)$ conjugates to its negative, so its eigenvalues $\pm1$ have equal multiplicity. Hence the commuting matrices $X_i$ and $Y_j$ take each of the four pairs of signs on a quarter of the space, $|X_i-Y_j|$ equals $2$ on half of the space and $0$ on the other half, and the second formula follows.
\end{proof}

\begin{proof}[\textbf{Proof of Theorem~\ref{thm:trace}}]
We proved that $r_2(L_1(\vN,\tau))\le4$. The normalized and the ordinary trace of $M_n(\C)$ give proportional distances, so $r_2\le4$ in the trace class of $n\times n$ matrices, and finitely many trace-class operators are approximated in trace norm by operators that live on a common finite-dimensional subspace. Hence $r_2(S_1)\le4$, and the inequality~\eqref{eq:quad-thm} holds for laws with finite second moments by the approximation of Section~\ref{sec:extremal}. Corollary~\ref{cor:extrap} now gives $r_s(S_1)\le2^{1+s/2}$ for $0<s\le2$ and shows that this value is not attained by laws with finite support when $s<2$. For the uniform laws on the matrices of Proposition~\ref{prop:simplex} with $p=1$,
\[
 \frac{a_s+b_s}{c_s}=2\Bigl(1-\frac1n\Bigr)\Bigl(\frac{2n}{n-1}\Bigr)^{s/2}=2^{1+s/2}\Bigl(1-\frac1n\Bigr)^{1-s/2},
\]
which tends to $2^{1+s/2}$ as $n\to\infty$. Equality in~\eqref{eq:quad-thm} for the laws of Example~\ref{ex:four} was computed there.
\end{proof}

Theorem~\ref{thm:trace} also gives the optimal constant for a fixed number of matrices, in the form with sums over pairs in which \citet{heinavaara2024} states roundness inequalities.

\begin{proposition}\label{prop:finite}
Let $n\ge2$ and $A_1,\ldots,A_n,B_1,\ldots,B_n\in S_1$. Then
\[
 \nlsum_{i<k}\|A_i-A_k\|_1+\nlsum_{i<k}\|B_i-B_k\|_1\le\sqrt{2(1-1/n)}\,\nlsum_{i,j}\|A_i-B_j\|_1,
\]
and the constant is optimal for each $n$.
\end{proposition}
\begin{proof}
Let $a_1$, $b_1$ and $c_1$ be the first moments for the uniform laws on the two lists; the assertion is $a_1+b_1\le2\sqrt{2(1-1/n)}\,c_1$. We use the averaging over permutations of \citet[Section~2.4]{heinavaara2024}. Let $\widetilde A_i$ be the direct sum of the operators $(n!)^{-2}A_{\sigma(i)}$ over all pairs $(\sigma,\eta)$ of permutations of the indices, and $\widetilde B_j$ the direct sum of the operators $(n!)^{-2}B_{\eta(j)}$. The trace norm is additive on direct sums, so $\|\widetilde A_i-\widetilde B_j\|_1=c_1$ for all $i$ and $j$, while $\|\widetilde A_i-\widetilde A_k\|_1=a_1/(1-1/n)$ and $\|\widetilde B_i-\widetilde B_k\|_1=b_1/(1-1/n)$ for $i\ne k$. Inequality~\eqref{eq:quad-thm} for the uniform laws on the new lists reads $a_1^2+b_1^2\le4(1-1/n)c_1^2$, and the Cauchy--Schwarz inequality gives the assertion. The matrices of Proposition~\ref{prop:simplex} with $p=1$ attain equality.
\end{proof}

\section{Schatten classes}\label{sec:schatten}
We now determine the roundness constants of all Schatten classes.

\begin{dashedbox}
\begin{theorem}[Schatten classes]\label{thm:main}
For every $0<s\le2$,
\begin{equation}\label{eq:main}
 r_s(S_p)=
 \begin{cases}
  2^{1+s(1/p-1/2)},&1\le p\le2,\\
  2^{1+s(1-2/p)},&2\le p\le\infty .
 \end{cases}
\end{equation}
In particular, if $1\le p\le2$, if $X$ and $Y$ are independent $S_p$-valued random variables with finite second moments, and if $X'$ and $Y'$ are independent copies of them, then
\begin{equation}\label{eq:quadratic}
 \E\|X-X'\|_p^2+\E\|Y-Y'\|_p^2\le2^{2/p}\,\E\|X-Y\|_p^2,
\end{equation}
with equality for the laws of Example~\ref{ex:four}. For $0<s<2$ and $p\ne2$, no pair of laws with finite support attains $r_s(S_p)$.
\end{theorem}
\end{dashedbox}

The case $p=1$ is Theorem~\ref{thm:trace}, and for $p=2$ the class $S_2$ is a Hilbert space, so that $r_2(S_2)=2$ and hence $r_s(S_2)=2$ for $s<2$ by Corollary~\ref{cor:extrap}. The lower bounds in~\eqref{eq:main} come from the matrices of Proposition~\ref{prop:simplex} when $p<2$, and from sign vectors in $\ell_p$ when $p>2$; \citet[p.~17]{heinavaara2024} notes that the lower bound of Naor and Oleszkiewicz at $p=1$ generalizes to $S_p$. For $p>2$ the upper bound at $s=2$ is the interpolation theorem of \citet{naoroleszkiewicz2020}, and Corollary~\ref{cor:extrap} extends it to smaller moments (Section~\ref{sec:large}). The main case is $1<p<2$ and $s=2$. There, the interpolation theorem applied between $S_1$ and $S_2$ gives $r_2(S_p)\le2^{4/p-1}$, which is larger than $2^{2/p}$. The theorem interpolates a bound for arbitrary arrays of operators $G_{ij}$, so it cannot use Theorem~\ref{thm:trace}, which concerns only arrays $X_i-Y_j$. We prove the bound $2^{2/p}$ in Section~\ref{sec:interior} by carrying the duality argument of Section~\ref{sec:trace} from operator norms to the norms of $S_q$ with $q=p/(p-1)$.

\subsection{The case \texorpdfstring{$1<p<2$}{1<p<2}}\label{sec:interior}
At the trace class we multiplied the dual columns of the two laws, whose operator norms were bounded atom by atom. In $S_q$ the dual columns come with a bound for an average of $q$th powers of their norms, and to bound a product of two such columns we need to know more about them. We therefore let the mean of their bottoms be a matrix $R$, and we choose $R$ so that the average of the matrices $(C_iC_i^*)^{q/2}$ over the dual columns $C_i$ is block diagonal, with a bottom block that we know explicitly (Lemma~\ref{lem:balance}). A three-lines argument then bounds the product of two such families of columns in $S_q$ (Lemma~\ref{lem:product}).

Throughout this subsection $1<p<2$ and $q=p/(p-1)>2$; all matrices are complex of size $n\times n$, or $2n\times n$ for columns, and we use the ordinary trace and the Schatten norms $\|\cdot\|_p$ and $\|\cdot\|_q$, also for columns. The column inequality~\eqref{eq:column-q} holds with these norms, because both of its sides are homogeneous of degree one in the trace.

\emph{\textbf{A parameter in the column inequality.}} In Section~\ref{sec:trace} the scalars $\beta$, $u$ and $v$ accounted for the different sizes of $a$ and $b$. Here we build a parameter $0<\lambda\le1$ into the column inequality instead, through weights $h_i$ that again satisfy $\E h_i^2=1$. With $d_{ik}$ and $f_i$ as in~\eqref{eq:weights}, let
\begin{equation}\label{eq:hweights}
 h_i^2=\lambda f_i^2+1-\lambda,\qquad\text{and for }t>1\text{ let}\qquad \kappa_t(\lambda)=\tfrac12\lambda^{1-t/2},\qquad \mu_t(\lambda)=(1-\tfrac12\lambda)^{1-t/2}.
\end{equation}

\begin{lemma}\label{lem:tuned}
Let $W,Z_1,\ldots,Z_m$ be matrices such that every difference $Z_i-Z_k$ is self-adjoint. Then
\begin{equation}\label{eq:tuned}
 \kappa_p(\lambda)\,\E d_{ik}^{2-p}\|Z_i-Z_k\|_p^p+\mu_p(\lambda)\,\|W\|_p^p\le\E_ih_i^{2-p}\Bigl\|\col{Z_i}{W}\Bigr\|_p^p .
\end{equation}
\end{lemma}
\begin{proof}
The case $\lambda=1$ is~\eqref{eq:column-q} with $q=p$. Let $\lambda<1$ and $\omega=\lambda/(2-\lambda)$. The map $F(G)=\trace G^{p/2}$ is concave and homogeneous of degree $p/2$ on positive semidefinite matrices, so for $u,v>0$,
\[
 (u+v)^{1-p/2}F(G+G')\ge u^{1-p/2}F(G)+v^{1-p/2}F(G'),
\]
as one sees by averaging $G/u$ and $G'/v$ with weights proportional to $u$ and $v$. We take $u=\lambda f_i^2$, $v=1-\lambda$, $G=Z_i^*Z_i+\omega W^*W$ and $G'=(1-\omega)W^*W$, average over $i$, and apply the column inequality~\eqref{eq:column-q} with $q=p$ and the bottom $\sqrt\omega\,W$ to the terms with $G$. The differences receive the coefficient $\kappa_p(\lambda)$, and the bottoms the coefficient
\[
 (\tfrac12\lambda)^{1-p/2}\omega^{p/2}+(1-\lambda)^{1-p/2}(1-\omega)^{p/2}=(1-\tfrac12\lambda)^{1-p/2}.\qedhere
\]
\end{proof}

\emph{\textbf{Dual columns with a prescribed mean.}} In Section~\ref{sec:trace} the bottoms of the dual columns had the scalar mean $2^{-1/2}$. Here we prescribe a matrix $R$ as their mean, and for each $R$ we take columns for which the weighted average of $\|C_i\|_q^q$ is least. We fix the following data for the rest of the subsection. Let $X_1,\ldots,X_m$ be self-adjoint matrices with weights $\pi_i>0$ such that $a=\E\|X_i-X_k\|_p^2>0$ and such that the numbers $d_{ik}=\|X_i-X_k\|_p/\sqrt a$ are the distances of points of a Euclidean space. After centering, these points satisfy~\eqref{eq:weights}, which defines $f_i$, and~\eqref{eq:hweights} defines $h_i$. Let $S_{ik}$ be the matrix that norms $X_i-X_k$ in $S_q$, namely
\[
 S_{ik}=\frac{\sgn(X_i-X_k)\,|X_i-X_k|^{p-1}}{\|X_i-X_k\|_p^{p-1}}\quad\text{if }d_{ik}>0,\qquad S_{ik}=0\quad\text{if }d_{ik}=0,
\]
so that $S_{ki}=-S_{ik}$, $\|S_{ik}\|_q\le1$ and $\trace(S_{ik}(X_i-X_k))=\|X_i-X_k\|_p$. Let $H_i=\E_kd_{ik}S_{ik}$, and write $\Herm V=\tfrac12(V+V^*)$. For a matrix $R$ we consider the families of columns $C_i=\scol{V_i}{T_i}$ that satisfy
\begin{equation}\label{eq:constraints}
 \Herm V_i=H_i,\qquad \E_iV_i=0,\qquad \E_iT_i=R,
\end{equation}
and we let
\begin{equation}\label{eq:mincost}
 m(R)=\min\,\E_ih_i^{2-q}\|C_i\|_q^q
\end{equation}
over these families. The family $V_i=H_i$, $T_i=R$ satisfies~\eqref{eq:constraints} because $\E_iH_i=0$, and the minimum exists because the objective is coercive. Every family that satisfies~\eqref{eq:constraints} has
\begin{equation}\label{eq:toptest}
 \E_i\real\trace(V_i^*X_i)=\E_i\trace(H_iX_i)=\tfrac12\E d_{ik}\|X_i-X_k\|_p=\tfrac12\sqrt a .
\end{equation}

The column inequality~\eqref{eq:tuned} bounds this minimum.

\begin{lemma}\label{lem:dualcost}
For every matrix $R$ we have $m(R)\le\kappa_q(\lambda)+\mu_q(\lambda)\|R\|_q^q$.
\end{lemma}
\begin{proof}
As in the proof of Lemma~\ref{lem:dual}, let $\mathcal E$ be the real space of the families of columns with a common bottom $W$ and self-adjoint differences $Z_i-Z_k$, and let
\[
 \Phi_R(Z,W)=\tfrac12\E d_{ik}\real\trace\bigl(S_{ik}(Z_i-Z_k)\bigr)+\real\trace(R^*W).
\]
On all families $(Z_i,W_i)_i$ we use the norm $(\E_ih_i^{2-p}\|\scol{Z_i}{W_i}\|_p^p)^{1/p}$. By trace duality, H\"older's inequality with the weights $\kappa_p(\lambda)d_{ik}^{2-p}$ on the pairs and $\mu_p(\lambda)$ on the bottom, and then the inequality~\eqref{eq:tuned}, the $q$th power of the norm of $\Phi_R$ on $\mathcal E$ is at most
\[
 2^{-q}\kappa_p(\lambda)^{1-q}\,\E_+d_{ik}^{q+(2-p)(1-q)}\|S_{ik}\|_q^q+\mu_p(\lambda)^{1-q}\|R\|_q^q,
\]
where $\E_+$ omits the pairs with $d_{ik}=0$. Since $(2-p)(1-q)=2-q$, the power of $d_{ik}$ is two, and the expression equals $\kappa_q(\lambda)+\mu_q(\lambda)\|R\|_q^q$. The Hahn--Banach theorem extends $\Phi_R$ to all families without increasing its norm. Under the pairing $\E_i\real\trace(V_i^*Z_i+T_i^*W_i)$ the $q$th power of the dual norm is $\E_ih_i^{2-q}\|\scol{V_i}{T_i}\|_q^q$, and testing on $\mathcal E$ as in Lemma~\ref{lem:dual} shows that the family that represents the extension satisfies~\eqref{eq:constraints}.
\end{proof}

\emph{\textbf{Choosing the mean.}} Lemma~\ref{lem:dualcost} bounds the trace of the average $\E_ih_i^{2-q}(C_iC_i^*)^{q/2}$. The next lemma chooses $R$ so that this average is block diagonal and its bottom block is, up to small errors, the multiple $\mu_q(\lambda)R^q$ of a power of the mean. A bottom block of this form commutes with $R$, and this property will cancel the imaginary powers in Lemma~\ref{lem:product} when we apply it.

\begin{lemma}\label{lem:balance}
For all $\eps,\eta>0$ there are a positive definite matrix $R$ and a family of columns $C_i$ that satisfies~\eqref{eq:constraints} such that
\begin{equation}\label{eq:balance}
 \E_ih_i^{2-q}(C_iC_i^*)^{q/2}=\begin{pmatrix}A&0\\0&B\end{pmatrix},\qquad B=(\mu_q(\lambda)+\eps)R^q-\eta I_n,
\end{equation}
where $A\ge0$, $B\ge0$ and $\trace A\le\kappa_q(\lambda)+n\eta$.
\end{lemma}
\begin{proof}
We first fix $R$, take a family that attains the minimum in~\eqref{eq:mincost}, and write $G_i=(C_i^*C_i)^{q/2-1}$. The function $C\mapsto\|C\|_q^q$ is differentiable, with derivative $q\real\trace(G C^*\Xi)$ at $C$ in the direction $\Xi$, where $G=(C^*C)^{q/2-1}$. Varying the bottoms $T_i$ by increments of mean zero, we find that the minimizing family has a matrix $P$ with
\begin{equation}\label{eq:P}
 h_i^{2-q}T_iG_i=P\qquad\text{for every }i .
\end{equation}
We claim that $m$ is differentiable at $R$, with
\begin{equation}\label{eq:envelope}
 \dd m(R)[\Xi]=q\real\trace(P^*\Xi).
\end{equation}
Indeed, compare the minimizing family with a family that satisfies~\eqref{eq:constraints} for $R+\Xi$. The change of the tops is a direction along which the constraints at $R$ are preserved, so it contributes nothing to the first-order term, and by the relation~\eqref{eq:P} the change of the bottoms contributes $q\real\trace(P^*\Xi)$. Since the objective is convex, $m(R+\Xi)\ge m(R)+q\real\trace(P^*\Xi)$. Conversely, adding $\Xi$ to every bottom of the minimizing family gives $m(R+\Xi)\le m(R)+q\real\trace(P^*\Xi)+o(\|\Xi\|)$.

Now we maximize over all invertible complex matrices $R$ the function
\begin{equation}\label{eq:barrier}
 m(R)-(\mu_q(\lambda)+\eps)\|R\|_q^q+q\eta\log|\det R| .
\end{equation}
By Lemma~\ref{lem:dualcost} it is at most $\kappa_q(\lambda)-\eps\|R\|_q^q+q\eta\log|\det R|$, which tends to $-\infty$ as $\|R\|_q\to\infty$ and as $R$ approaches a singular matrix along a bounded sequence. The function $m$ is convex, hence continuous, so the maximum is attained. Multiplying all the bottoms on the left by a unitary matrix $U$ does not change $C_i^*C_i$, hence $m(UR)=m(R)$, and by the polar decomposition some maximizer $R$ is positive definite. Since $\dd\log|\det R|[\Xi]=\real\trace(R^{-1}\Xi)$, the vanishing of the derivative of~\eqref{eq:barrier} at $R$ in every direction, computed with the formula~\eqref{eq:envelope}, reads
\begin{equation}\label{eq:Popt}
 P=(\mu_q(\lambda)+\eps)R^{q-1}-\eta R^{-1}.
\end{equation}
Finally, $(C_iC_i^*)^{q/2}=C_iG_iC_i^*$. By the relation~\eqref{eq:P} and the constraints~\eqref{eq:constraints}, the lower left block of $\E_ih_i^{2-q}C_iG_iC_i^*$ is $P\,\E_iV_i^*=0$ and its lower right block is $P\,\E_iT_i^*=PR$, which is the matrix $B$ of~\eqref{eq:balance} by~\eqref{eq:Popt}. This average is positive semidefinite and its trace is $m(R)$, so $A\ge0$, $B\ge0$ and $\trace A=m(R)-\trace B\le\kappa_q(\lambda)-\eps\|R\|_q^q+n\eta$.
\end{proof}

\emph{\textbf{A product of two columns.}} The last ingredient bounds the $S_q$ norms of products of columns by averages of the kind that Lemma~\ref{lem:balance} controls. The matrices in it need not commute, which is why the bound involves a supremum over imaginary powers.

\begin{lemma}\label{lem:product}
Let $C_i$ and $D_j$ be $2n\times n$ matrices, let $u_i,v_j>0$, let $M$ be a positive definite matrix of size $2n$, and let $q>2$. Put $\Sigma_C=\nlsum_iu_i(C_iC_i^*)^{q/2}$ and $\Sigma_D=\nlsum_jv_j(D_jD_j^*)^{q/2}$. Then
\begin{equation}\label{eq:product}
 \nlsum_{i,j}u_iv_j\|C_i^*MD_j\|_q^q\le\sup_{t\in\reals}\trace\bigl(\Sigma_CM^{q/2+\ii t}\Sigma_DM^{q/2-\ii t}\bigr).
\end{equation}
\end{lemma}
\begin{proof}
Let $C_i=U_i|C_i|$ and $D_j=W_j|D_j|$ be polar decompositions, and for $0\le\real z\le1$ let
\[
 F_{ij}(z)=|C_i|^{qz/2}\,U_i^*M^{qz/2}W_j\,|D_j|^{qz/2},
\]
where the powers of $|C_i|$ and $|D_j|$ are taken on their supports and are zero on their kernels. These functions are bounded and continuous on the strip and analytic in its interior, and $F_{ij}(2/q)=C_i^*MD_j$, which we denote by $K_{ij}$. On the line $\real z=0$ they are contractions. On the line $\real z=1$, with $t=\tfrac q2\imag z$, the trace property gives
\[
 \nlsum_{i,j}u_iv_j\|F_{ij}(z)\|_2^2=\trace\bigl(\Sigma_CM^{q/2+\ii t}\Sigma_DM^{q/2-\ii t}\bigr),
\]
which is at most the right side $\Lambda$ of~\eqref{eq:product}. Let $\sigma$ be the left side of~\eqref{eq:product}, let $K_{ij}=J_{ij}|K_{ij}|$ be polar decompositions, and apply the three-lines lemma to the function
\[
 z\mapsto\nlsum_{i,j}u_iv_j\trace\bigl(|K_{ij}|^{q(1-z/2)}J_{ij}^*F_{ij}(z)\bigr),
\]
whose value at $z=2/q$ is $\sigma$. On the line $\real z=0$ its modulus is at most $\sigma$, by trace duality, and on the line $\real z=1$ it is at most $\sigma^{1/2}\Lambda^{1/2}$, by the Cauchy--Schwarz inequality. Hence $\sigma\le\sigma^{1-1/q}\Lambda^{1/q}$, that is, $\sigma\le\Lambda$.
\end{proof}

\begin{proof}[\textbf{Proof of Theorem~\ref{thm:main} for $1<p<2$}]
\emph{\textbf{Reductions.}} As in Section~\ref{sec:trace}, the dilation $A\mapsto\bigl(\begin{smallmatrix}0&A\\A^*&0\end{smallmatrix}\bigr)$ multiplies all distances in $\|\cdot\|_p$ by $2^{1/p}$, and finitely many operators of $S_p$ are approximated by operators on a common finite-dimensional subspace. So it suffices to prove that $r_2(F)\le2^{2/p}$ for every finite set $F$ of self-adjoint $n\times n$ matrices with the distance of $S_p$. Suppose that $r_2(F)>2^{2/p}$. Since $2^{2/p}>2$, Theorem~\ref{thm:lift}(b) gives a pair of laws that attains $r_2(F)$, with atoms $X_i$ and $Y_j$ and weights $\pi_i$ and $\nu_j$, whose distances within each law are distances of points of a Euclidean space. With $a=a_2$, $b=b_2$ and $c=c_2$ we have $a+b>2^{2/p}c$, and we may assume that $a\ge b$. We normalize the distances of the first law by $\sqrt a$, as in~\eqref{eq:weights}.

If $b=0$, the second law is a point mass at some $Y_0$. Inequality~\eqref{eq:tuned} with $\lambda=1$, $Z_i=X_i-Y_0$ and $W=0$, followed by H\"older's inequality and $\E f_i^2=1$, gives
\[
 \tfrac12a^{p/2}\le\E_if_i^{2-p}\|X_i-Y_0\|_p^p\le c^{p/2},
\]
which contradicts $a>2^{2/p}c$. Hence $b>0$, and we normalize the distances of the second law by $\sqrt b$.

\emph{\textbf{The product.}} Let
\[
 \alpha=\sqrt{\frac a{a+b}},\qquad \beta=\sqrt{\frac b{a+b}},\qquad \lambda=2\beta^2\in(0,1].
\]
We fix $\eps,\eta>0$ and apply Lemma~\ref{lem:balance} to the first law with the parameter $1$ and to the second law with the parameter $\lambda$. For the first law we obtain weights $f_i$, a mean $R_X$, columns $C_i=\scol{V_i}{T_i}$ and blocks $A_X$ and $B_X$; for the second law, weights $g_j$ with $g_j^2=\lambda\widetilde g_j^{\,2}+1-\lambda$, where $\widetilde g_j$ is defined by~\eqref{eq:weights} for the second law, a mean $R_Y$, columns $\scol{U_j}{L_j}$ and blocks $A_Y$ and $B_Y$. Let
\[
 D_j=\col{L_j}{-U_j},\qquad M=\begin{pmatrix}\alpha R_Y^{-1}&0\\0&\beta R_X^{-1}\end{pmatrix},\qquad K_{ij}=C_i^*MD_j=\alpha V_i^*R_Y^{-1}L_j-\beta T_i^*R_X^{-1}U_j .
\]
By the constraints~\eqref{eq:constraints}, and since $R_X$ and $R_Y$ are positive definite, $\E_jK_{ij}=\alpha V_i^*$ and $\E_iK_{ij}=-\beta U_j$. With $\real\trace(U_jY_j)=\real\trace(U_j^*Y_j)$ and the identity~\eqref{eq:toptest} for both laws, we obtain
\begin{equation}\label{eq:pairp}
 \E\real\trace\bigl(K_{ij}(X_i-Y_j)\bigr)=\tfrac12(\alpha\sqrt a+\beta\sqrt b)=\tfrac12\sqrt{a+b}.
\end{equation}

\emph{\textbf{The bound in $S_q$.}} We apply Lemma~\ref{lem:product} with $u_i=\pi_if_i^{2-q}$ and $v_j=\nu_jg_j^{2-q}$. By the block form~\eqref{eq:balance}, $\Sigma_C$ is block diagonal with the blocks $A_X$ and $B_X$, and $\Sigma_D$ is block diagonal with the blocks $B_Y$ and $A_Y$, because the columns $D_j$ arise from $\scol{U_j}{L_j}$ by exchanging the blocks and changing one sign. In the trace on the right side of~\eqref{eq:product}, the first block contributes $\alpha^q\trace(A_XR_Y^{-q}B_Y)$, since $B_Y$ commutes with $R_Y$, and the second contributes $\beta^q\trace(A_YR_X^{-q}B_X)$, since $B_X$ commutes with $R_X$. The imaginary powers thus cancel for every $t$. Since $0\le R_Y^{-q}B_Y\le\mu_q(\lambda)+\eps$ and $0\le R_X^{-q}B_X\le\mu_q(1)+\eps$, the bounds on $\trace A_X$ and $\trace A_Y$ in~\eqref{eq:balance} give
\begin{equation}\label{eq:budgetp}
 \sigma:=\E f_i^{2-q}g_j^{2-q}\|K_{ij}\|_q^q\le\alpha^q(\mu_q(\lambda)+\eps)(\kappa_q(1)+n\eta)+\beta^q(\mu_q(1)+\eps)(\kappa_q(\lambda)+n\eta).
\end{equation}
By independence $\E f_i^2g_j^2=1$, so H\"older's inequality yields
\[
 \E\|K_{ij}\|_q^2=\E\bigl(f_i^{2-q}g_j^{2-q}\|K_{ij}\|_q^q\bigr)^{2/q}(f_ig_j)^{2-4/q}\le\sigma^{2/q}.
\]
With the pairing~\eqref{eq:pairp}, trace duality and the Cauchy--Schwarz inequality, it follows that $\tfrac12\sqrt{a+b}\le\sqrt c\,\sigma^{1/q}$. We insert the bound~\eqref{eq:budgetp} and let $\eps$ and $\eta$ tend to zero. Since
\[
 \kappa_q(1)=\tfrac12,\qquad \mu_q(1)=2^{q/2-1},\qquad \kappa_q(\lambda)=\tfrac12(2\beta^2)^{1-q/2},\qquad \mu_q(\lambda)=\alpha^{2-q},
\]
the right side of~\eqref{eq:budgetp} tends to $\tfrac12\alpha^q\alpha^{2-q}+\tfrac12\beta^q\beta^{2-q}=\tfrac12$. Consequently $\tfrac12\sqrt{a+b}\le2^{-1/q}\sqrt c$, that is, $a+b\le2^{2-2/q}c=2^{2/p}c$, a contradiction. Hence $r_2(S_p)\le2^{2/p}$.

\emph{\textbf{Conclusion.}} Example~\ref{ex:four} shows that the laws there attain equality in~\eqref{eq:quadratic}. Corollary~\ref{cor:extrap} gives the upper bound in~\eqref{eq:main} for $s<2$ and shows that it is not attained by laws with finite support. The uniform laws on the matrices of Proposition~\ref{prop:simplex}, which after division by a power of their size have the same distances in $S_p$, give
\[
 \frac{a_s+b_s}{c_s}=2\Bigl(1-\frac1n\Bigr)\Bigl(\frac{2n}{n-1}\Bigr)^{s/2}2^{-s(1-1/p)}\longrightarrow2^{1+s(1/p-1/2)}\qquad(n\to\infty).\qedhere
\]
\end{proof}

\subsection{The case \texorpdfstring{$p>2$}{p>2} and the spaces \texorpdfstring{$L_p$}{Lp}}\label{sec:large}
We now complete the proof of Theorem~\ref{thm:main}, and then record what its examples, which are diagonal matrices, imply for the spaces $L_p$.

\begin{proof}[\textbf{Proof of Theorem~\ref{thm:main} for $p>2$}]
For $2<p<\infty$ the class $S_p$ is the complex interpolation space $[S_\infty,S_2]_\theta$ with $\theta=2/p$, so \citep[Theorem~1.5]{naoroleszkiewicz2020} gives $r_2(S_p)\le2^{1+2(1-\theta)}=2^{3-4/p}$; for $p=\infty$ the value $2^{3-4/p}=8$ bounds $r_2$ in every metric space. Corollary~\ref{cor:extrap} then gives $r_s(S_p)\le2^{1+s(1-2/p)}$ for $0<s\le2$, and shows that for $s<2$ this value is not attained by laws with finite support. For the lower bound when $p<\infty$, let $X$ and $Y$ be diagonal matrices whose diagonals are independent uniform sign vectors on two disjoint blocks of $n$ positions and zero elsewhere. Then $\|X-Y\|_p=(2n)^{1/p}$, and $\|X-X'\|_p$ has the law of $2B_n^{1/p}$, where $B_n$ is a binomial variable with parameters $n$ and $\tfrac12$. Hence
\[
 \frac{a_s+b_s}{c_s}=2^{1+s-s/p}\,\E(B_n/n)^{s/p}\longrightarrow2^{1+s(1-2/p)}\qquad(n\to\infty),
\]
by bounded convergence. For $p=\infty$ the same matrices have $\|X-Y\|_\infty=1$ and $\|X-X'\|_\infty=2$ unless $X=X'$, so the ratio is $2^{1+s}(1-2^{-n})$.
\end{proof}

\begin{remark}[Real and rectangular matrices]
Real matrices form a subspace of the complex Schatten classes. Conversely, regarding a complex matrix as a real matrix of twice the size repeats each singular value, which multiplies all distances in $\|\cdot\|_p$ by $2^{1/p}$, and padding by zeros turns rectangular matrices into square ones. The constants~\eqref{eq:main} therefore hold for real and for rectangular matrices of unbounded size as well.
\end{remark}

\begin{remark}[The spaces $L_p$]\label{rem:commutative}
The laws in the proof for $p>2$, and those of Example~\ref{ex:four}, consist of diagonal matrices, so they live in $\ell_p$. With the theorems above they have two consequences for the roundness constants of $L_p$, which \citet{naoroleszkiewicz2020} determined in part and for which they conjectured the value $r_s(L_p)=2^{\max\{1,\,s-1,\,1+s(1-2/p)\}}$ for all $s,p\ge1$ \citep[Conjecture~1.3]{naoroleszkiewicz2020}. First, $r_s(L_p)=2^{1+s(1-2/p)}$ for $p\ge2$ and all $0<s\le2$; this formula confirms the conjectured value in the range $p\ge2$, $1\le s\le p/(p-1)$, where it was open. Second, for $1\le p<2$ and $p\le s\le p/(p-1)$, their bound $r_s(L_p)\le2^{s/p}$ \citep[Theorem~1.2]{naoroleszkiewicz2020} is attained by the four diagonal matrices of Example~\ref{ex:four}, so $r_s(L_p)=2^{s/p}$ there, which is larger than the conjectured value when $p<s<p/(p-1)$. In particular $r_2(L_p)=r_2(S_p)=2^{2/p}$ for $1\le p\le2$, whereas $r_s(L_p)=2^{\max\{1,s/p\}}<r_s(S_p)$ for $1\le p<2$ and $1\le s<2$.
\end{remark}

\section{Applications to metric geometry}\label{sec:metric}
Roundness constants obstruct bi-Lipschitz embeddings, and Theorem~\ref{thm:moments} transfers quadratic inequalities to smaller moments. We give one application of each kind. For metric spaces $K$ and $F$, the \emph{distortion} $c_F(K)$ is the infimum of the numbers $D\ge1$ for which some map $\phi\colon K\to F$ and some $\alpha>0$ satisfy $\alpha\,d_K(x,y)\le d_F(\phi(x),\phi(y))\le D\alpha\,d_K(x,y)$ for all $x,y\in K$; for a class of spaces $F$ we take the infimum over its members. Applying the inequality~\eqref{eq:round} to the images of two laws on $K$, we see that
\begin{equation}\label{eq:dist}
 c_F(K)\ge\bigl(r_s(K)/r_s(F)\bigr)^{1/s}\qquad(s>0).
\end{equation}
Among the target spaces below are the $\CAT(0)$ spaces, the geodesic metric spaces in which every midpoint $w$ of two points $x$ and $x'$ satisfies $d(z,w)^2\le\tfrac12d(z,x)^2+\tfrac12d(z,x')^2-\tfrac14d(x,x')^2$ for every point $z$. Applying this inequality at $z=y$ and at $z=y'$, and using $d(y,y')^2\le2d(y,w)^2+2d(y',w)^2$, one obtains the quadrilateral inequality
\begin{equation}\label{eq:quadrilateral}
 d(x,x')^2+d(y,y')^2\le d(x,y)^2+d(x,y')^2+d(x',y)^2+d(x',y')^2 .
\end{equation}

\begin{proposition}\label{prop:bipartite}
For $n\ge2$, the complete bipartite graph $K_{n,n}$ with its graph metric satisfies
\[
 c_{S_1}(K_{n,n})=\sqrt{2-2/n},\qquad c_{L_1}(K_{n,n})=2-2/n,\qquad c_{\ell_2}(K_{n,n})=2\sqrt{1-1/n},
\]
and the least distortion of $K_{n,n}$ in a $\CAT(0)$ space is $\sqrt2$.
\end{proposition}
\begin{proof}
Vertices in different parts are at distance one and distinct vertices of one part at distance two, so the uniform laws on the two parts give $r_s(K_{n,n})\ge2^{1+s}(1-1/n)$. Since $r_2(S_1)=4$, $r_2(\ell_2)=2$ and $r_1(L_1)=2$, the three lower bounds follow from the bound~\eqref{eq:dist} with $s=2$, $s=2$ and $s=1$. For the upper bounds we exhibit embeddings. In the trace class we use the matrices of Proposition~\ref{prop:simplex} with $p=1$, whose distances are $\sqrt{2n/(n-1)}$ within each part and $1$ between the parts. In $\ell_2$ we use two regular simplices of unit vectors in orthogonal subspaces, with the distances $\sqrt{2n/(n-1)}$ and $\sqrt2$, and in $L_1$ the indicators of the rows and of the columns of an $n\times n$ grid with the counting measure, with the distances $2n$ and $2(n-1)$. For a $\CAT(0)$ space, the quadrilateral inequality~\eqref{eq:quadrilateral}, applied to the image of a four-cycle, gives $8\le4D^2$ for an embedding of distortion $D$. For the upper bound we take the Euclidean product of two stars, each made of $n$ unit intervals glued at a common endpoint, and map the vertices of one part to the pairs of a leaf of the first star and the center of the second, and the vertices of the other part to the pairs of the center and a leaf. The distances are $2$ and $\sqrt2$, and the product of two stars is a $\CAT(0)$ space.
\end{proof}

Thus $K_{n,n}$ embeds in the trace class with distortion less than $\sqrt2$ for every $n$, while its distortion in $L_1$ tends to $2$.

For the second application we turn to spaces with a curvature bound. Besides the $\CAT(0)$ spaces we consider the space $\PP_2(\HH)$ of Borel probability measures with finite second moment on a separable real Hilbert space $\HH$, with the quadratic Wasserstein distance $W_2$; for $\HH=\reals^n$ it is an Alexandrov space of nonnegative curvature \citep[Section~1.3]{andoninaorneiman2018}. Both kinds of spaces satisfy a quadratic inequality, and Theorem~\ref{thm:moments} then gives them the roundness constants of the trace class.

\begin{proposition}\label{prop:curvature}
Let $0<s\le2$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item Every $\CAT(0)$ space $\Xc$ satisfies $r_s(\Xc)\le2^{1+s/2}$, and no smaller bound holds for all of them.
\item The Wasserstein space satisfies $r_s(\PP_2(\HH))\le2^{1+s/2}$, with equality when $\dim\HH\ge3$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Averaging~\eqref{eq:quadrilateral} over independent $X$, $X'$, $Y$ and $Y'$ gives $r_2(\Xc)\le4$, and Corollary~\ref{cor:extrap} gives the bound. For the two parts of $K_{n,n}$ in the product of stars of Proposition~\ref{prop:bipartite}, the ratio $(a_s+b_s)/c_s$ is $2^{1+s/2}(1-1/n)$.

(b) Let the first law have atoms $\mu_i$ with weights $\pi_i$, and fix an atom $\nu$ of the second law. For each $i$ we take an optimal coupling of $\mu_i$ and $\nu$ and disintegrate it over $\nu$. Let $Z$ have the law $\nu$, let the indices $i$ and $k$ be independent with the law $\pi$ and independent of $Z$, and given $(Z,i,k)$ let $U$ and $U'$ be drawn independently from the kernels of $\mu_i$ and $\mu_k$ at $Z$. Given $(i,k)$, the pair $(U,U')$ couples $\mu_i$ and $\mu_k$, and given $Z$ the vectors $U$ and $U'$ are independent with a common law. Therefore
\[
 \E_{i,k}W_2(\mu_i,\mu_k)^2\le\E\|U-U'\|^2=2\,\E\|U-\E(U\mid Z)\|^2\le2\,\E\|U-Z\|^2=2\,\E_iW_2(\mu_i,\nu)^2 .
\]
Averaging over $\nu$ gives $a_2\le2c_2$, and likewise $b_2\le2c_2$, so $r_2(\PP_2(\HH))\le4$ and Corollary~\ref{cor:extrap} applies. For the equality, \citet[Theorem~1]{andoninaorneiman2018} show that the square root of the metric of $K_{n,n}$ embeds in $\PP_2(\reals^3)$ with distortion $1+\eps$ for every $\eps>0$. The images of the uniform laws on the two parts have $(a_s+b_s)/c_s\ge2^{1+s/2}(1-1/n)(1+\eps)^{-s}$, and a linear isometry of $\reals^3$ into $\HH$ induces an isometry of the Wasserstein spaces.
\end{proof}

The inequality $a_2\le2c_2$ in the proof of~(b) is the Lang--Schroeder--Sturm inequality, which holds in every Alexandrov space of nonnegative curvature; see \citep[Section~1.4]{andoninaorneiman2018}. So the upper bound of part~(b) extends to these spaces. The trace class has the same constants $2^{1+s/2}$, although it does not satisfy the quadrilateral inequality: for the four matrices of Example~\ref{ex:four} the left side of~\eqref{eq:quadrilateral} is $8$ and the right side is $4$.

\begin{aiusage}
The results in this paper were developed through extensive use of an AI assistant (OpenAI's GPT~Pro). None of the claims were obtained zero-shot: they emerged through sustained back-and-forth discussion, including failed attempts, counterexamples, audits, and repairs. The author also used AI assistants (GPT and Claude) to help organize and polish the writing.
\end{aiusage}

\aiacknowledgements

\appendix
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\begingroup
\renewcommand{\contentsname}{Appendix contents}
\tableofcontents
\endgroup

\section{Noncommutative \texorpdfstring{$L_p$}{Lp} spaces}\label{app:lp}
In this appendix we prove the properties of the logarithmic determinant that Section~\ref{sec:trace} uses, and we bound the roundness constants of the noncommutative $L_p$ spaces of an arbitrary von Neumann algebra $\vN$. For $1\le p<\infty$ we use the Haagerup space $L_p(\vN)$, and $L_\infty(\vN)=\vN$; when $\vN$ has a faithful normal tracial state $\tau$, the space $L_p(\vN)$ is isometric to the tracial space $L_p(\vN,\tau)$.

\subsection{The logarithmic determinant}
The next lemma contains properties~(i) and~(ii) of the logarithmic determinant $\ell$ of Section~\ref{sec:trace}.

\begin{lemma}\label{lem:det}
Let $\tau$ be a faithful normal tracial state on $\vN$, let $j\ge1$, and let $\ell(C)=\tau_j(\log|C|)$ for invertible $C\in M_j(\vN)$. Then $\ell(CD)=\ell(C)+\ell(D)$ for invertible $C$ and $D$. If $C$ is block triangular with invertible diagonal blocks, then $\ell(C)$ is the sum of the values of $\ell$ on these blocks.
\end{lemma}
\begin{proof}
The first assertion is the multiplicativity of the determinant of \citet{fugledekadison1952}; we recall a proof because it also gives the second. For a smooth path $A(t)$ of positive invertible elements, differentiating $\log A=\int_0^\infty((1+u)^{-1}-(A+u)^{-1})\dd u$ and using the trace property gives $\tfrac{\mathrm d}{\mathrm dt}\tau_j(\log A)=\tau_j(A^{-1}A')$. For a smooth path $C(t)$ of invertible elements, the choice $A=C^*C$ yields $\tfrac{\mathrm d}{\mathrm dt}\ell(C)=\real\tau_j(C^{-1}C')$, and the path $C(t)D$, with $D$ a fixed invertible element, has the same derivative. Every invertible $C$ has the form $e^{\ii h}|C|$ with $h$ bounded and self-adjoint, and the path $e^{\ii th}|C|^t$ joins $1$ to $C$; integrating along it gives $\ell(CD)-\ell(D)=\ell(C)$. If $N$ is strictly block triangular, then $(1+tN)^{-1}N$ has zero diagonal blocks, so $\ell$ is constant along the path $1+tN$ and $\ell(1+N)=0$. A block triangular $C$ with invertible diagonal blocks is the product of its block diagonal part and a factor $1+N$ of this kind, and the second assertion follows.
\end{proof}

\subsection{Roundness constants of noncommutative \texorpdfstring{$L_p$}{Lp} spaces}
For an arbitrary von Neumann algebra we prove the following bound, which is weaker than Theorem~\ref{thm:main} when $1<p<2$.

\begin{theorem}\label{thm:lp}
Let $\vN$ be a nonzero von Neumann algebra, let $1\le p\le\infty$ and $0<s\le2$, and let
\[
 \delta(p)=
 \begin{cases}
  \min\{\tfrac12,\,\tfrac2p-1\},&1\le p\le2,\\
  1-\tfrac2p,&2\le p\le\infty .
 \end{cases}
\]
Then $r_s(L_p(\vN))\le2^{1+s\delta(p)}$.
\end{theorem}

By Theorem~\ref{thm:main}, the bound is attained by $S_p$ when $p=1$ and when $p\ge2$, and at $p=\infty$ also by the bounded operators on an infinite-dimensional Hilbert space, since the laws of Section~\ref{sec:large} have finite rank. For $p=1$ the theorem covers the predual of every von Neumann algebra and the dual of every $C^*$-algebra. For $1<p<2$ the Schatten class $S_p$ has a smaller constant, but the proof in Section~\ref{sec:interior} uses compactness in finite dimension, in the maximization of~\eqref{eq:barrier}. For general algebras we argue differently, and pass the bound $r_2\le4$ of Theorem~\ref{thm:trace} from $L_1$ to $L_p$ with $1<p<2$ through independent stable copies; the result improves the interpolation bound $2^{4/p-1}$ when $p<\tfrac43$.

\begin{lemma}\label{lem:stable}
Let $\tau$ be a faithful normal tracial state on $\vN$ and let $1<p<2$. For every finite subset $\{A_1,\ldots,A_m\}$ of $L_p(\vN,\tau)$ and every $\eps>0$ there are a von Neumann algebra with a faithful normal tracial state and elements $B_1,\ldots,B_m$ of its $L_1$ space such that $|\|B_i-B_k\|_1-\|A_i-A_k\|_p|\le\eps$ for all $i$ and $k$. Consequently $r_2(L_p(\vN,\tau))\le4$.
\end{lemma}
\begin{proof}
We use the independent copies that underlie the embedding of \citet{junge2000}; for a finite set only the following elementary computation is needed. By density and the dilation of Section~\ref{sec:trace} we may assume that the $A_i$ are bounded and self-adjoint. Let $\theta_1,\theta_2,\ldots$ be independent symmetric $p$-stable random variables on a probability space $(\Omega,\Pr)$, with characteristic function $e^{-|t|^p}$; since $p>1$, the number $\gamma_p=\E|\theta_1|$ is finite. In the tensor power $\vN^{\bar\otimes n}$ let $A^{(j)}$ act as $A$ in the $j$th factor and as the identity in the others, and let
\[
 \Psi_n(A)=\frac1{\gamma_pn^{1/p}}\nlsum_{j=1}^n\theta_j\otimes A^{(j)}\in L_1\bigl(L_\infty(\Omega)\bar\otimes\vN^{\bar\otimes n},\ \Pr\otimes\tau^{\otimes n}\bigr).
\]
For a fixed self-adjoint $A$ the copies $A^{(j)}$ commute, and under $\tau^{\otimes n}$ their joint spectral distribution is the $n$th power of the spectral distribution of $A$. If $\lambda_1,\ldots,\lambda_n$ are independent with this distribution, then $\nlsum_j\theta_j\lambda_j$ has, given the $\lambda_j$, the law of $(\nlsum_j|\lambda_j|^p)^{1/p}\theta_1$, so
\[
 \|\Psi_n(A)\|_1=\E\Bigl(\frac1n\nlsum_{j=1}^n|\lambda_j|^p\Bigr)^{1/p}\longrightarrow\|A\|_p\qquad(n\to\infty),
\]
by the law of large numbers and bounded convergence. The map $\Psi_n$ is linear, and we apply this limit to each difference $A_i-A_k$ separately, which gives the elements $B_i=\Psi_n(A_i)$ for large $n$. The last assertion follows from Theorem~\ref{thm:trace}.
\end{proof}

\begin{proof}[\textbf{Proof of Theorem~\ref{thm:lp}}]
By Corollary~\ref{cor:extrap} it suffices to prove that $r_2(L_p(\vN))\le2^{1+2\delta(p)}$. For $p=\infty$ the right side is $8$, which bounds $r_2$ in every metric space, and for $p=2$ the space is a Hilbert space, where $r_2=2$.

\emph{\textbf{Tracial algebras.}} Let $\vN$ have a faithful normal tracial state $\tau$. For $p=1$ the bound is Theorem~\ref{thm:trace}, and for $1<p<2$ Lemma~\ref{lem:stable} gives the bound $4$. It remains to prove the bounds $2^{4/p-1}$ for $1<p<2$ and $2^{3-4/p}$ for $2<p<\infty$, which we do with the argument of \citet[Theorems~1.5 and~1.6]{naoroleszkiewicz2020}. For laws with atoms indexed by $i$ and $j$, consider arrays $G=(G_{ij})$ in $L_p(\vN,\tau)$ with the norm $\|G\|_{2,p}=(\E\|G_{ij}\|_p^2)^{1/2}$, and the linear map
\[
 \mathcal DG=\bigl((\E_j(G_{ij}-G_{kj}))_{i,k},\ (\E_i(G_{ij}-G_{il}))_{j,l}\bigr),
\]
whose target carries the $\ell_2$ sum of the two norms of the same kind. For $G_{ij}=X_i-Y_j$, the squares of the norms of $\mathcal DG$ and of $G$ are $a_2+b_2$ and $c_2$. The norm of $\mathcal D$ is at most $\sqrt8$ for every $p$, by Jensen's inequality and the triangle inequality, and at most $\sqrt2$ for $p=2$, because the two components of $\mathcal DG$ come from orthogonal projections of $G$ onto orthogonal subspaces of functions of $i$ and of $j$. Let $p_0=1$ if $p<2$ and $p_0=\infty$ if $p>2$, and let $1/p=(1-\theta)/p_0+\theta/2$. Complex interpolation between $p_0$ and $2$, carried out entrywise with the analytic families $z\mapsto\|A\|_pU(|A|/\|A\|_p)^{p((1-z)/p_0+z/2)}$ for the polar decompositions $A=U|A|$ of the entries and of the entries of a dual array, bounds the norm of $\mathcal D$ at $p$ by $(\sqrt8)^{1-\theta}(\sqrt2)^{\theta}$. Squaring gives $2^{4/p-1}$ and $2^{3-4/p}$.

\emph{\textbf{General algebras.}} Let $1\le p<\infty$ and $p\ne2$. By the reduction theorem of \citet[Theorem~3.1 and Remark~3.4]{haagerupjungexu2010}, $L_p(\vN)$ is isometric to a subspace of a Banach space that contains an increasing directed family of isometric copies of tracial spaces $L_p(\mathcal R,\tau_{\mathcal R})$, for finite von Neumann algebras $\mathcal R$ with normal faithful finite traces, whose union is dense. Rescaling a finite trace to a state multiplies all distances by a constant. Finitely many elements of $L_p(\vN)$ are therefore approximated, within any $\eps>0$, by elements of one member of the family, and the bound for tracial algebras passes to $L_p(\vN)$.
\end{proof}

\section{A remainder for Hermitian matrices of a common trace}\label{app:remainder}
When one of the two laws has differences of small rank, the quadratic inequality~\eqref{eq:quad-thm} holds with an explicit remainder, by an elementary argument. In this appendix $X$ and $Y$ are independent random Hermitian matrices of a fixed size with finite second moments and with the same deterministic trace, for instance density matrices; $X'$ and $Y'$ are independent copies; $\|A\|_{\HS}^2=\trace(A^*A)$; and $a$, $b$ and $c$ are the second moments $a_2$, $b_2$ and $c_2$ for the trace norm. Let
\[
 u=\|\E X-\E Y\|_{\HS}^2,\qquad V_X=\E\|X-X'\|_{\HS}^2,\qquad Q_X=\E\operatorname{Var}\bigl(\|Y-X\|_1\mid X\bigr).
\]

\begin{proposition}\label{prop:rank}
For traceless Hermitian matrices $A$ and $B$, the quantity
\[
 \mathcal R(A,B)=(\|A\|_1+\|B\|_1)^2-\|A-B\|_1^2-8\trace(AB)
\]
is nonnegative. Moreover
\begin{equation}\label{eq:rank}
 4c-a-b=8u+(4V_X-a)+2Q_X+\E\mathcal R(Y-X,Y'-X).
\end{equation}
Hence $a+b+8u+2Q_X\le4c$ whenever $a\le4V_X$, and in particular when $\rank(X-X')\le4$ almost surely, which holds if $\rank(X-C)\le2$ almost surely for a fixed Hermitian matrix $C$.
\end{proposition}
\begin{proof}
Let $\alpha=\|A\|_1$ and $\beta=\|B\|_1$; we may assume that both are positive and that $\alpha\ge\beta$. The positive and the negative part of $A$ each have trace $\tfrac12\alpha$. We choose independently a rank-one eigenprojection $P$ of the positive part and a rank-one eigenprojection $Q$ of the negative part, with probabilities proportional to the eigenvalues. Then $A_0=\tfrac12\alpha(P-Q)$ has expectation $A$ and trace norm $\alpha$. We choose $B_0$ from $B$ in the same way, independently of $A_0$. Since $\|\cdot\|_1^2$ is convex and $\E\trace(A_0B_0)=\trace(AB)$, we have $\mathcal R(A,B)\ge\E\mathcal R(A_0,B_0)$, and it suffices to prove that $\mathcal R(A_0,B_0)\ge0$.

On the sum of the ranges of $A_0$ and $B_0$, padded to dimension four, the matrix $G=A_0-B_0$ is traceless and is a difference of two positive semidefinite matrices of rank at most two. Its eigenvalues are therefore $p_1\ge p_2\ge0\ge-q_2\ge-q_1$ with $p_1+p_2=q_1+q_2$, and a direct expansion gives
\[
 4\|G\|_{\HS}^2-\|G\|_1^2=2(p_1-p_2)^2+2(q_1-q_2)^2\ge\gamma(G)^2,
\]
where $\gamma(M)=\lambda_1(M)-\lambda_2(M)+\lambda_3(M)-\lambda_4(M)$ for the eigenvalues of $M$ in decreasing order. Adding a positive semidefinite matrix of rank one and trace $v$ raises each ordered eigenvalue, by amounts whose sum is $v$, so it changes $\gamma$ by at most $v$; the same holds for subtracting such a matrix. Passing from $A_0$ to $G$ takes one addition and one subtraction of trace $\tfrac12\beta$, so $\gamma(G)\ge\gamma(A_0)-\beta=\alpha-\beta\ge0$. Substituting $\|G\|_{\HS}^2=\tfrac12(\alpha^2+\beta^2)-2\trace(A_0B_0)$, we obtain $\mathcal R(A_0,B_0)\ge0$.

For the identity~\eqref{eq:rank}, given $X$ the norms $\|Y-X\|_1$ and $\|Y'-X\|_1$ are independent with a common law, so the mean square of their sum is $4c-2Q_X$. Also $\E\trace((Y-X)(Y'-X))=\E\|X-\E Y\|_{\HS}^2=\tfrac12V_X+u$. These two identities give~\eqref{eq:rank}. The assertion on ranks uses $\|G\|_1^2\le\rank(G)\,\|G\|_{\HS}^2$.
\end{proof}

The constants in Proposition~\ref{prop:rank} are sharp. Let $P_1,\ldots,P_4$ be mutually orthogonal projections of rank one. If $X$ is uniform on $\{\tfrac12(P_1+P_2),\tfrac12(P_3+P_4)\}$ and $Y$ uniform on $\{\tfrac12(P_1+P_3),\tfrac12(P_2+P_4)\}$, then $a=b=2$ and $c=1$, so the constant $4$ is attained by density matrices of rank two. The deterministic matrices $X=P_1$ and $Y=P_2$ have $4c-a-b=16$ and $u=2$, so the coefficient $8$ of $u$ is the largest possible. For $X=P_1$ and $Y$ uniform on $\{P_1,P_2\}$ we have $4c-a-b=6$, $u=\tfrac12$ and $Q_X=1$, so the coefficient $2$ of $Q_X$ is the largest possible when that of $u$ is $8$. The hypothesis $a\le4V_X$ can fail, for instance when $X$ is uniform on $m$ mutually orthogonal projections of rank three, each divided by three, where $a-4V_X=\tfrac43(1-1/m)$.

\end{document}